\documentclass[11pt,a4paper]{article}
\usepackage[left=31mm,right=31mm,top=30mm,bottom=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[square,numbers,sort&compress]{natbib}
\usepackage[hidelinks,pdfauthor={Ziqing Ding},
  pdftitle={Prescribed Returns and Common Switching Laws for Planar Matrix Products}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\DeclareMathOperator{\tr}{tr}
\newcommand{\A}{\mathcal A}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb S^1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\DOI}[1]{\url{https://doi.org/#1}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\renewenvironment{abstract}
  {\par\begingroup\small\noindent\textbf{Abstract.}\enspace\ignorespaces}
  {\par\endgroup}
\newcommand{\PP}{\mathbb P^1}
\newcommand{\Om}{\Omega}
\newcommand{\Gm}{\Gamma}
\newcommand{\e}{\varepsilon}
\newcommand{\NN}{\mathcal N}
\newcommand{\HH}{G_{\rm inv}}
\DeclareMathOperator{\arsinh}{arsinh}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Fr}{F}

\title{Prescribed returns and common switching laws\\for planar matrix products}
\author{Ziqing Ding\\[3pt]
\small School of Mathematical Sciences, Nanjing Normal University\\
\small Nanjing 210023, China}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $\A$ be a finite family of invertible planar matrices which
do not decrease area. If every switching law has unbounded partial
products, we characterize the sequences of times along which the
products of some law are bounded. In the case of infinite returns
we obtain a series criterion for growth along a single law. We
also give conditions under which the critical values for bounded
returns and for mean Li--Yorke chaos along the same sequence of
times are different.
\end{abstract}

\section{Introduction}

Rota and Strang \citep{rota} introduced the joint spectral radius of
a family of matrices. The lower spectral radius describes the minimum
exponential growth rate of the products of a given length
\citep{gurvits,morris}. When the exponential growth rate is one, one
may further consider the order of growth of the norms of the products.
For the largest norm of a product of length $n$, see Varney and
Morris \citep{varney}. A related question for a sequence of matrices
is whether all its partial products are bounded. For certain locally
constant $\SL_2(\R)$-cocycles, Bochi and Rams
\citep[Lemmas~6.1 and~6.2]{bochi} obtained bounded products by
successively shortening suitable directions. On the other hand, in
the study of semigroups of M\"obius transformations, Jacques and Short
\citep[Theorem~4.2]{jacques} characterized the semigroups for which
every composition sequence escapes. Between boundedness and escape
there is the case where the partial products are unbounded but return
infinitely often to a bounded set. In this paper we consider which
times can be prescribed for these returns and how the choice of the
times affects mean Li--Yorke chaos.

Let $\A$ be a nonempty finite subset of $\GL_2(\R)$ and let
$\Om=\A^\N$ with the product topology, where $\A$ is given the
discrete topology. For a switching law $\omega=(A_1,A_2,\ldots)\in\Om$,
let
\[
       P_0(\omega)=I,\qquad P_n(\omega)=A_n\cdots A_1,\quad n\ge1.
\]
For a finite word $w=(A_1,\ldots,A_n)$, we write $P_j(w)=A_j\cdots A_1$
for $1\le j\le n$ and $P(w)=P_n(w)$, where $n=|w|$. Denote by $\Gm$ the set of
all such products, including the empty product $I$, and by $G$ its
closure in the space of real $2\times2$ matrices. We use the Euclidean norm
and the corresponding operator norm. Throughout, $\N=\{1,2,\ldots\}$. Given
$\tau=\{t_1<t_2<\cdots\}\subset\N$, we say that the products of
$\omega$ are relatively compact along $\tau$ if
\begin{equation}\label{samplecompact}
    \sup_{i\ge1}\big(\norm{P_{t_i}(\omega)}+
                     \norm{P_{t_i}(\omega)^{-1}}\big)<\infty .
\end{equation}
For $\tau=\N$ this means relative compactness in $\GL_2(\R)$ of
the whole sequence. If $|\det A|\ge1$ for all $A\in\A$, boundedness
of the products suffices, since
$\norm{P^{-1}}=\norm P/|\det P|$. In general the powers of
$\diag(1,1/2)$ show why the inverse bound is needed.

For $D\in\SL_2(\R)$ with spectral radius $\rho(D)>1$, denote its
expanding and contracting lines by $D^+$ and $D^-$, respectively.
Consider pairs of generators $D,J\in\A$ for which
\begin{equation}\label{flip}
       \det D=1,\quad \rho(D)>1,\quad
       \det J=-1,\quad JD^+=D^- .
\end{equation}
Whenever such pairs exist, let $\alpha$ and $\gamma$ be the least
and greatest values of $\log\rho(D)$ among them. Our first result
is as follows.

\begin{theorem}\label{schedule}
Let $|\det A|\ge1$ for every $A\in\A$ and suppose that every
switching law has unbounded partial products. Then there exists a
switching law with bounded partial products along $\tau$ if and only
if some pair in $\A$ satisfies \eqref{flip} and, for some integer
$l\ge1$,
\begin{equation}\label{energy}
             \sum_{\substack{s,t\in\tau\\ t-s\ge l}}
                          e^{-\gamma(t-s)}<\infty .
\end{equation}
If the gaps $g_i=t_{i+1}-t_i$ tend to infinity, this condition
is equivalent to $\sum_i e^{-\gamma g_i}<\infty$.
\end{theorem}

The integer $l$ allows several observations within a bounded distance
of the same return. For gaps tending to infinity, the last assertion
gives a simple example. Suppose that a pair satisfies \eqref{flip}
and that
\begin{equation}\label{loglog}
        \gamma g_i=\log i+b\log\log i+O(1).
\end{equation}
Since $e^{-\gamma g_i}$ is comparable to $1/(i(\log i)^b)$,
boundedness along $\tau$ is possible precisely when $b>1$. If we
allow some of the observations to be omitted, we have the following
consequence.

\begin{corollary}\label{density}
Under the hypotheses of Theorem~\ref{schedule}, assume that
\eqref{flip} is satisfied by a pair of generators and
$g_i=c\log i+O(1)$ with $c>0$. Then
\[
 \max_{\omega\in\Om,\,R<\infty}
 \limsup_{N\to\infty}\frac1N
       \#\{1\le i\le N:\norm{P_{t_i}(\omega)}\le R\}
       =\frac{1}{1+\lfloor 1/(\gamma c)\rfloor}.
\]
One can choose $\omega$ and $R$ so that the limit exists and
equals the right hand side.
\end{corollary}

The following example illustrates the role of the two generators in
\eqref{flip}.
\begin{example}\label{basic}
Let
\[
 D=\begin{pmatrix}2&0\\0&1/2\end{pmatrix},\qquad
 J=\begin{pmatrix}0&1\\1&1\end{pmatrix}.
\]
Starting from $(1,1)^{\mathsf t}$, the product $xy$ of the two
coordinates remains unchanged under $D$ and increases by $y^2$
under $J$. If this orbit were bounded, both coordinates would be
bounded away from zero. Hence $J$ could occur only finitely often,
and the subsequent powers of $D$ would make the first coordinate
unbounded. However,
\[
         D^mJD^m=\begin{pmatrix}0&1\\1&4^{-m}\end{pmatrix}.
\]
Concatenating these words for $m=1,2,\ldots$, we obtain bounded
products at their ends since $\prod_{m\ge1}(1+4^{-m})<\infty$.
Here $\alpha=\gamma=\log 2$. By Theorem~\ref{returns} the largest
number of visits up to time $n$ to a fixed sufficiently large ball
is of order $n/\log(2n)$.
\end{example}

In Example~\ref{basic} the norms may become large between consecutive
returns. To estimate the least possible growth of the partial products,
put
\[
 B(n)=\min_{w\in\A^n}\max_{0\le j\le n}\norm{P_j(w)} .
\]
We say that $\A$ admits infinite returns if for some $\omega$ and
$R<\infty$ we have $\norm{P_j(\omega)}\le R$ for infinitely many $j$.
Write $a_n\asymp b_n$ if their ratio is bounded above and below by
positive constants independent of $n$.

\begin{theorem}\label{peak}
Assume that $|\det A|\ge1$ for each $A\in\A$ and every law has
unbounded partial products. If $\A$ does not admit infinite returns,
then $B(n)\ge c\sqrt n$ for some $c>0$. If $\A$ admits infinite
returns, then
\[
                 B(n)\asymp\sqrt{n/\log(2n)} .
\]
In the latter case, for any nondecreasing $f\colon\N\to[2,\infty)$
there exists a switching law $\omega$ with
$\norm{P_j(\omega)}=O(f(j))$ if and only if
\begin{equation}\label{growthsum}
                  \sum_{j=1}^{\infty}
                  \frac{1}{f(j)^2\log f(j)}<\infty .
\end{equation}
Such a law can be chosen to return infinitely often to a fixed ball.
\end{theorem}

The word attaining $B(n)$ may depend on $n$. Indeed, in the case
of infinite returns no single law satisfies
$\norm{P_j(\omega)}=O(\sqrt j)$, while for each $\delta>0$ one can
choose a returning law with
$\norm{P_j(\omega)}=O(\sqrt j\,(\log(2j))^\delta)$. In this case
the lower spectral radius is one, as is seen by taking roots along
a bounded subsequence. The same is true of the single shear
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$,
although its powers grow linearly and admit no infinite returns.

Dai et al.\ \citep{dai13,dai17} studied fiber-chaotic switching laws.
A switching law $\omega$ is called \emph{fiber-chaotic} if
\begin{equation}\label{fiber}
 \liminf_{n\to\infty}\norm{P_n(\omega)v}=0,\qquad
 \limsup_{n\to\infty}\norm{P_n(\omega)v}=\infty
                          \quad\text{for all }v\ne0 .
\end{equation}
The same law is required for all $v$, whereas in pointwise
stabilization the law may depend on the initial vector
\citep{jungers}. For the corresponding question concerning mean
Li--Yorke chaos, let $v=x-y$. Since
$P_n(\omega)x-P_n(\omega)y=P_n(\omega)v$, the mean distances
between these two orbits in the Euclidean metric and in the metric
truncated at one are, respectively,
\[
 M_N^\tau(v)=\frac1N\sum_{i=1}^N\norm{P_{t_i}(\omega)v},\qquad
 T_N^\tau(v)=\frac1N\sum_{i=1}^N\min\{1,\norm{P_{t_i}(\omega)v}\}.
\]
We omit the superscript when $t_i=i$. We say that the plane is
\emph{mean scrambled along $\tau$} for the given metric and law if
the corresponding means have lower limit zero and positive upper
limit for each $v\ne0$. We will also consider the stronger assertion
that for every $v\ne0$,
\begin{equation}\label{four}
 \begin{aligned}
 \liminf_N M_N^\tau(v)&=0,& \limsup_N M_N^\tau(v)&=\infty,\\
 \liminf_N T_N^\tau(v)&=0,& \limsup_N T_N^\tau(v)&=1.
 \end{aligned}
\end{equation}
In either case the subsequences may depend on $v$. A set is residual
if it contains a countable intersection of dense open sets.

\begin{theorem}\label{observe}
Assume that $\norm W\ge1$ for every $W\in\Gm$.
\begin{enumerate}
\item In ordinary time the following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumii}{\textup{(\roman{enumii})}}
\item The plane is mean scrambled for some law in the Euclidean metric.
\item The plane is mean scrambled for some law in the truncated metric.
\item A residual set of laws satisfies \eqref{four}.
\item There exists a fiber-chaotic law and there exists a law with
relatively compact partial products.
\end{enumerate}
For any fixed $\tau$ for which some law satisfies \eqref{samplecompact},
the first three conditions along $\tau$ are equivalent to the existence
of a fiber-chaotic law.
\item Suppose that no law has relatively compact partial products,
that $\A$ admits infinite returns and that either $|\det A|\ge1$
for all $A\in\A$ or
\begin{equation}\label{shorten}
             \inf_{P\in\Gm}\norm{Pv}=0\qquad(v\ne0).
\end{equation}
Then a fiber-chaotic law exists if and only if there is no common invariant
interval in the projective line. In this case, for each nondecreasing
$f\ge2$ satisfying \eqref{growthsum} one can choose a fiber-chaotic
law with $\norm{P_j(\omega)}=O(f(j))$.
\item Under the hypotheses of \textup{(2)}, assume that
$\gamma(t_{i+1}-t_i)=\log i+b\log\log i+O(1)$.
For $b>0$ the three conditions \textup{(i)}--\textup{(iii)}
along $\tau$ are equivalent to the existence of a fiber-chaotic law.
For $b\le0$ and any fixed law,
\[
 \dim_{\mathrm H}\{v\in\mathbb S^1:\liminf_N T_N^\tau(v)=0\}=0.
\]
Consequently the plane cannot be mean scrambled along $\tau$ in
either metric in this last case.
\end{enumerate}
\end{theorem}

Here a common invariant interval means a proper nondegenerate
closed arc of the projective line mapped into itself by each
generator. In part (2), Theorem~\ref{returns} below implies that all
absolute determinants are at least one and that a pair satisfying
\eqref{flip} exists. In part (3), $\gamma$ is the largest $\log\rho(D)$ for these pairs.
For instance, adjoin
$2\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)$
to the family in Example~\ref{basic}. Any bounded sequence of
products can contain this matrix only finitely often, since each
occurrence multiplies the absolute determinant by four. The two
original matrices alone have unbounded partial products under
every law. Of the two arcs between their coordinate axes only
the first quadrant is invariant under $J$, and the new matrix
takes some interior points out of it. By Section~\ref{passage}
this excludes every common invariant interval. Hence for
$0<b\le1$ a residual set of laws satisfies \eqref{four}, although
no law has bounded products at all the prescribed times.

In fact, the proof of part (3) gives the positive assertion if
$\gamma g_i\ge\log i+b\log\log i-O(1)$ for some $b>0$ and the
negative assertion if $a\log i\le g_i$ and
$\gamma g_i\le\log i+O(1)$ for some $a>0$. For $g_i/\log i\to c>0$
these apply when $c>1/\gamma$ and $c<1/\gamma$, respectively.
At the critical rate, bounds on the last product alone give
no bound on the sum of the preceding observations. We shall use
a finite number of occurrences of a matrix increasing area to
control both quantities. For a group with a cusp, the least number
of occurrences of an additional matrix needed in a finite test can
be any given integer $m\ge2$, even with its eigenvalues fixed
(Theorems~\ref{budget} and~\ref{least}). For ordinary time the
relation between the two means in the presence of a contracting
product is given in Appendix~\ref{app}.

\section{The number of returns to a bounded set}\label{bounds}

Let $\A$ be as in Section~1. We shall use the following two conditions.
\begin{align}
 &\sup_{j\ge0}\big(\norm{P_j(\eta)}+\norm{P_j(\eta)^{-1}}\big)<\infty
                        \quad\text{for some }\eta\in\Om,\label{compact}\\
 &\norm W<1\quad\text{for some }W\in\Gm.\label{contract}
\end{align}
The first is \eqref{samplecompact} for some law in ordinary time.
The second implies \eqref{shorten} by taking powers of $W$, while
in \eqref{shorten} the choice of products may depend on the vector.
For $R\ge1$ and any word $w$ of length at least $n$, finite or infinite, put
\[
 N_R(n,w)=\#\{1\le j\le n:\norm{P_j(w)}\le R\},\qquad
 \NN(n,R)=\max_{w\in\A^n}N_R(n,w).
\]

\begin{theorem}\label{returns}
Suppose that no law has relatively compact partial products and one of the following holds.
\begin{enumerate}
\item[\textup{(a)}] $|\det A|\ge1$ for every $A\in\A$.
\item[\textup{(b)}] Every product has norm at least one and for
each $v\ne0$ there are products sending $v$ arbitrarily close to zero.
\end{enumerate}
Then, for $n\ge1$ and $R\ge2$,
\begin{equation}\label{count}
 \NN(n,R)\le C n\frac{\log(2R)}{\log(2n)} .
\end{equation}
Moreover, the following conditions are equivalent.
\begin{enumerate}
\item There exist $D,J\in\A$ with $\det D=1$, $\rho(D)>1$,
$\det J=-1$ and $JD^+=D^-$.
\item The identity is a limit of products of nonempty words.
\item $\A$ admits infinite returns.
\item $\sup_n\NN(n,R)=\infty$ for some fixed $R$.
\end{enumerate}
If these conditions fail, then $\NN(n,R)\le C R^p$ independently
of $n$, where one may take $p=2$ in case \textup{(a)}.

If they hold, then $|\det A|\ge1$ for every $A\in\A$. There are
$c>0$, $R_0\ge2$ and one $\omega\in\Om$ such that for all $n\ge2$
and $R\ge R_0$,
\begin{equation}\label{lower}
 N_R(n,\omega)\ge c n\min\left\{1,\frac{\log R}{\log(2n)}\right\}.
\end{equation}
With $\gamma$ as in Section~1, we also have
\begin{equation}\label{identity}
 \min_{1\le |w|\le n}\norm{P(w)-I}\asymp e^{-\gamma n/2}.
\end{equation}
\end{theorem}

In particular, under either hypothesis of Theorem~\ref{returns},
if all determinants are positive, the identity is separated from
the nonempty products and $\NN(n,R)\le CR^p$. When all
determinants are at least one the bound is $CR^2$.
The condition on the two eigenlines in \eqref{flip} may be compared
with the heteroclinic connections studied by Avila, Bochi and Yoccoz
\citep[Theorem~4.1]{aby} on the boundary of a component of uniform
hyperbolicity. There a finite product may connect eigenlines of
two different periodic products. Here one reversing generator
connects the two eigenlines of the same generator. For further
results on the components and their boundaries, see
Christodoulou \citep{christo}.

Let $m(P)=\min_{\norm v=1}\norm{Pv}$. Since the matrices are of
order two,
\[
        m(P)=\norm{P^{-1}}^{-1}=\frac{|\det P|}{\norm P}.
\]
We say that $I$ is isolated if $\norm{P(w)-I}\ge\e$ for some
$\e>0$ and every nonempty word $w$. If two partial products $P_i$
and $P_j$ with $i<j$ are close, the intervening word has product
$P_jP_i^{-1}$. To use isolation we therefore need an estimate of
$\norm{P_i^{-1}}$ in terms of $\norm{P_i}$. In the following, $c$
and $C$ denote positive constants which may vary from line to line
and depend on $\A$. A fixed change of coordinates affects only
these constants in \eqref{count} and in the polynomial bounds.

\begin{lemma}\label{packing}
\begin{enumerate}
\item Under hypothesis \textup{(b)} of Theorem~\ref{returns}, there
exist $c,p>0$ such that $m(P)\ge c\norm P^{-p}$ for every $P\in\Gm$.
If $I$ is isolated, then $\NN(n,R)\le C R^{4+4p}$.
\item Under hypothesis \textup{(a)} of Theorem~\ref{returns}, if
$I$ is isolated, then $\NN(n,R)\le C R^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) For each $W\in\Gm$ the condition $\norm{Wu}<1/2$ defines
an open subset of the unit circle $\T$. By \eqref{shorten} these
sets cover $\T$. Choose a finite subcover indexed by
$\mathcal F\subset\Gm$ and take
$L\ge2$ larger than the norms of these products. Given $P\in\Gm$,
put $s=\norm P\ge1$. Let $u$ be a left singular vector of $P$
corresponding to $s$. Applying the preceding estimate successively
to the current direction of $u$, we obtain a product $V$ of
$j=\lceil\log_2(4s)\rceil$ members of $\mathcal F$ with
$\norm{Vu}\le 2^{-j}$. By the singular value decomposition and
the failure of \eqref{contract},
\[
       1\le\norm{VP}\le s2^{-j}+L^j m(P)\le1/4+L^j m(P).
\]
This gives the first assertion. If $i<j$ and
$\norm{P_i},\norm{P_j}\le R$, then $P_jP_i^{-1}$ is a product
of a nonempty word. Thus, if $I$ is isolated,
\[
  \e\le\norm{P_jP_i^{-1}-I}
      \le c^{-1} R^p\norm{P_j-P_i}.
\]
Disjoint balls of radius $c\e R^{-p}/3$ about these matrices lie
in a ball of radius $O(R)$ in the four-dimensional matrix space.
Comparison of their volumes proves (1).

(2) Choose a relatively compact open neighborhood $V$ of $I$ in
$\GL_2(\R)$ such that $V^{-1}V$ contains no product of a nonempty
word. The sets $VP_j$ are pairwise disjoint. Right multiplication
by $P$ has Jacobian $|\det P|^2$, so all these sets have the
same positive measure for
\[
                 d\mu(B)=|\det B|^{-2}\,dB ,
\]
where $dB$ denotes Lebesgue measure. If $\norm{P_j}\le R$, then
$VP_j\subset\{\norm B\le C R,\ |\det B|\ge c\}$. In polar
coordinates $(r,\varphi)$ for the first column of $B$, write the
second column as $(s,t)$ in the orthonormal frame determined by
the first one. Then $|\det B|=r|t|$. Since
\[
   \int_{|t|\ge c/r}\frac{r\,dt}{r^2t^2}=\frac{2}{c},
\]
integration over $r\le CR$, $|s|\le CR$ and $0\le\varphi<2\pi$
gives a bound $C'R^2$ for the measure of this set. This proves (2).
\end{proof}

A polynomial bound $\NN(n,R)\le C R^p$ implies \eqref{count},
since for $m=\NN(n,R)>0$ we have
\[
 m\log(2n)\le m\log(2CR^p)+m\log(n/m)\le C'n\log(2R).
\]

\subsection{Products preserving area in absolute value}

Until the end of Proposition~\ref{unit} suppose that $|\det A|=1$
for every $A\in\A$ and that \eqref{compact} fails. No product of
a nonempty word can have bounded positive powers. In fact, each
partial product obtained by repeating the word is a power multiplied
on the left by one of finitely many prefixes, and
$\norm{P^{-1}}=\norm P$. We first consider an invariant interval
in the real projective line $\PP$ and then a common invariant line
in $\R^2$.

\begin{lemma}\label{cone}
Suppose that $|\det A|=1$ for all $A\in\A$ and \eqref{compact}
fails. If the matrices have a common invariant interval, then
\eqref{count} holds. If, in addition, all determinants are positive,
then $I$ is isolated.
\end{lemma}
\begin{proof}
Choose coordinates so that the interval is the projectivization of
the closed first quadrant. Up to multiplying each matrix by a sign
we may assume that all its entries are nonnegative. Indeed the
image of the quadrant with the origin removed is connected and
lies in the union of two opposite quadrants with the origin removed.
These changes of sign preserve the determinants and the norms of
all products.
For $x,y>0$, put $q(x,y)=xy$. If
$A=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
and $(x',y')^{\mathsf t}=A(x,y)^{\mathsf t}$, then
\begin{equation}\label{gain}
 q(x',y')-q(x,y)=acx^2+(ad+bc-1)xy+bdy^2\ge0 .
\end{equation}
Indeed $ad+bc\ge |ad-bc|=1$. If $ac=bd=0$, the letter is
diagonal or antidiagonal. The latter is excluded, since its square
would be $I$. Hence for all nondiagonal letters the increase is
at least $c_0\min(x,y)^2$ with a common $c_0>0$.
All diagonal letters expand the same coordinate. In fact, if the
logarithms of their first entries had opposite signs, we could
keep the partial sums bounded by choosing a term of sign opposite
to the current sum. A zero logarithm is also excluded. Exchanging
the coordinates if necessary, we can assume that all the diagonal
letters increase the first coordinate.

Consider a word of length $n$ and the orbit of $(1,1)^{\mathsf t}$.
Call $j$ a visit if $\norm{P_j}\le R$. Put $m=N_R(n,w)$ and
$L=\log(2R)$. Group successive visits together if all letters
between the two visits are diagonal. For two visits in the same
group the intervening product has norm at most $R^2$. Since each
diagonal step increases $\log x$ by at least a fixed positive
number, a group has at most $C_1L$ members. This is also true
if there are no diagonal letters.

Suppose $m\ge 2C_1L$, the other case being immediate from
$\log(2n)\le2n$. Between consecutive groups there are at least
$m/(2C_1L)$ disjoint gaps, each containing a nondiagonal step.
At least half of these gaps have length at most $4C_1 nL/m$.
Let $M\ge2$ bound the norms of the letters. In each such gap,
just before a nondiagonal step both coordinates are at most
$\sqrt2 R M^{4C_1 nL/m}$, by starting at the preceding visit.
As $xy\ge1$, the increase in \eqref{gain} is at least
$c R^{-2}M^{-8C_1 nL/m}$. At the last visit $xy\le R^2$. Hence
\[
   \frac{m}{4C_1L}\,cR^{-2}M^{-8C_1nL/m}\le R^2 .
\]
Taking logarithms and using $m\le n$ gives
$\log(2m)\le C_2 nL/m$. Adding $\log(n/m)$ proves \eqref{count}.

Now suppose $\det A=1$ for all $A$. If there were products tending
to $I$, the nonnegative representatives would also tend to $I$,
since they cannot tend to $-I$. The total increase of $xy$ would
tend to zero. Here $a,d>0$. While $x\ge1$, any step with $c>0$
costs at least $ac$ in \eqref{gain}. At an upper triangular
nondiagonal step the term $bdy^2$ forces $y$ to be small, so
$x\ge1/y$ implies $ax+by>2$ for sufficiently small total increase.
Finiteness makes these choices uniform. Starting at $x=1$, we see
by induction that after the first nondiagonal step $x$ stays above
two. Products of diagonal letters alone are also separated from $I$.
This is a contradiction.
\end{proof}

\begin{lemma}\label{affine}
Suppose that $|\det A|=1$ for all $A\in\A$ and \eqref{compact}
fails. If the matrices have a common invariant real line, then
$I$ is isolated and \eqref{count} holds.
\end{lemma}
\begin{proof}
Take the common line to be the point at infinity. The induced
affine maps have the form $z\mapsto az+b$, $a\ne0$. The moduli
of the two diagonal entries of a corresponding triangular matrix
are $|a|^{1/2}$ and $|a|^{-1/2}$. Thus bounds on $|\log|a||$ and
$|b|$ give bounds on both the matrix and its inverse.
A slope $-1$ is impossible by squaring. All translations are
nontrivial and have the same sign, since translations of opposite
signs could be chosen successively to keep their sum bounded.
If the nonzero values of $\log|a|$ have only one sign, a product
sufficiently close to $I$ can use only translations. These have
a positive minimum absolute displacement when present. This
proves isolation in this case, including the case when all the
letters are translations.

Suppose now that both signs occur. By squaring we obtain two
affine maps $f,h$ given by words, with slopes $a_f>1$ and
$0<a_h<1$. Write $p_f,p_h$ for their fixed points. If they
coincide, balancing the logarithms gives \eqref{compact}.
Otherwise there are words with slopes in $[a_h,a_f]$ and
arbitrarily large translation parts of the sign of $p_h-p_f$.
Indeed, compose on the right with $f$ when the current log slope
is nonpositive and with $h$ otherwise. In coordinates centered
at $p_f$ the former step does not change the translation part,
and the latter adds the current slope times $(1-a_h)(p_h-p_f)$.
The latter step occurs infinitely often. Returning to the original
coordinates changes the translation part by a bounded amount.

We claim that there cannot be arbitrarily large translation parts
of both signs with slope moduli in a fixed compact subinterval of
$(0,\infty)$. To see this, keep the current slope modulus in
$[a_h,a_f]$ at the beginning of each stage. After composing on
the right with one of these words, a bounded number of right
factors $f,h$ restores the slope modulus to $[a_h,a_f]$. The
translation added by the corrections is bounded in modulus by
a constant $D_0$ independent of the size of the chosen translation.
This follows from the bounded number of factors and the bounds
on the intermediate slope moduli. Fix two words with opposite
translation parts of modulus greater than $(D_0+1)/a_h$.
Accounting for the sign of the current slope, choose the word
whose contribution opposes the current translation. The net
change after correction still has this sign and has modulus
between one and a fixed constant. Thus the translations stay
bounded. Since only finitely many fixed words are used, the bounds
extend to all intermediate letter times.
This construction used multiplication on the right. To return
to our convention, write $Q_j=C_1\cdots C_j$. The reversed list
$C_n,\ldots,C_1$ has $i$th partial product $Q_{n-i}^{-1}Q_n$.
These products and their inverses have bounds independent of
$i,n$. Since the alphabet is finite, taking a subsequence on
which each fixed prefix stabilizes gives \eqref{compact}, a
contradiction.

A letter with negative slope composed on the left of the words
constructed from $f,h$ would give the opposite sign of unbounded
translations. So would repetitions of a translation of opposite
sign, or another expanding and contracting pair in the reverse
order of their fixed points. All slopes are therefore positive.
After reflection if necessary, each expanding fixed point lies to
the left of every contracting fixed point and all translations are
positive. Choose $z_0$ between the two finite lists of fixed
points of the generators. The interval $[z_0,+\infty]$ is invariant.
By Lemma~\ref{cone}, $I$ is isolated. The estimate now follows in
all cases from Lemma~\ref{packing}(2).
\end{proof}

\begin{proposition}\label{unit}
If $|\det A|=1$ for all $A\in\A$ and \eqref{compact} fails, then
\eqref{count} holds. If $I$ is not isolated, the matrices have a
common invariant interval.
\end{proposition}
\begin{proof}
By Lemma~\ref{packing}(2) it suffices to consider the case
where $I$ is not isolated. Denote by $S$ the semigroup induced
on $\PP$ by the nonempty products of positive determinant. In
$\PSL_2(\R)$, the identity is an accumulation point of $S$.
Indeed, no nonempty word has product $\pm I$, and all products
sufficiently close to $I$ have determinant one. Thus $S$ is not
semidiscrete, that is, the identity is a limit point of $S$. Also $S$ cannot be dense, since the elliptic
elements form a nonempty open set and have lifts with bounded
powers.

Suppose that $S$ is elementary, i.e., it has a finite orbit in
the closed hyperbolic disc. A finite orbit in the hyperbolic
plane is impossible, as each element is hyperbolic or parabolic.
A nonempty finite invariant set on the boundary would be fixed
pointwise by every element of $S$. A reversing letter fixes
the same points, since its square belongs to $S$ and its two
real eigenvalues have different moduli. Otherwise its square
would be scalar. Thus the matrices have a common invariant line,
contrary to Lemma~\ref{affine}.

It follows from \citet[Theorem~1.8]{jacques} that $S$ preserves
an interval $J$. This classification applies to the positive
determinant products and does not require $S$ to be finitely
generated. To obtain an interval for the original family, let
$K_1$ and $K_2$ be the sets of image and kernel lines, respectively,
of the limits
\[
        \lim_{i\to\infty} Q_i/\norm{Q_i},
         \qquad Q_i\in\Gm,\quad \norm{Q_i}\longrightarrow\infty.
\]
Failure of \eqref{compact} gives unbounded products, so compactness
of the unit sphere gives such limits. They have rank one by the determinant condition.
Both sets are closed by a diagonal argument. Left multiplication
gives $AK_1\subset K_1$ and right multiplication gives
$A^{-1}K_2\subset K_2$. Both sets are infinite, since a finite
one would be permuted by $S$.
For limits of positive determinant products, the image belongs
to $J$ and the kernel lies outside $\operatorname{int}J$. For
the former assertion apply $Q_i$ to a point of $J$ different
from the limiting kernel. For the latter apply $Q_i^{-1}$ to a
point of the complementary arc different from the limiting image
and use the adjugate formula. For a sequence of negative determinant,
multiplying on the right by a fixed reversing letter preserves the
limiting image, and multiplying on the left preserves the limiting
kernel. Thus $K_1\subset J$ and $K_2\cap\operatorname{int}J=\varnothing$.

Let $V$ be the component of $\PP\setminus K_2$ containing
$\operatorname{int}J$. It contains all but at most two points of
$K_1$. Each $AV$ avoids $K_2$ and contains infinitely many
points of $K_1$, so it meets $\operatorname{int}J$. Hence
$AV\subset V$. Since $K_2$ is infinite, $\overline V$ is a proper
invariant interval. Lemma~\ref{cone} completes the proof.
\end{proof}

\subsection{Reduction to the area preserving matrices}\label{mixed}

Suppose that \eqref{compact} fails and denote by $\A_0$ the family
of generators preserving area in absolute value, that is,
\[
                     \A_0=\{A\in\A:|\det A|=1\}.
\]
Suppose first that $|\det A|\ge1$ for all $A\in\A$. Up to the
last visit to the ball of radius $R$ there are at most
$C\log(2R)$ letters outside $\A_0$, since at that visit the
absolute determinant is at most $R^2$. Moreover, all products
sufficiently close to $I$ use only letters in $\A_0$. If $\A_0$
is empty, $I$ is isolated and Lemma~\ref{packing} applies.
Otherwise, group the visits according to the number of letters
outside $\A_0$ already used. If $i$ is the first visit in such
a group and $j$ is another one, then $P_jP_i^{-1}$ is a product
from $\A_0$ of norm at most $R^2$. Let $l$ be the length from
the first to the last visit in the group. If $l\ge\sqrt n$,
Proposition~\ref{unit} applied to this segment gives at most
\[
       C l\frac{\log(2R^2)}{\log(2l)}
       \le C' l\frac{\log(2R)}{\log(2n)}
\]
visits after the first. The lengths of these segments sum to
at most $n$. The shorter groups and all the first visits together
contribute at most $C(1+\sqrt n)\log(2R)$. This proves
\eqref{count}. If $I$ is not isolated, Proposition~\ref{unit}
also gives a common invariant interval for $\A_0$.

Next suppose that some $D\in\A$ satisfies $|\det D|<1$, that
\eqref{shorten} holds and that \eqref{contract} fails. In this
case the number of letters outside $\A_0$ need not be controlled
by the final determinant. We prove instead that $I$ is isolated,
so that Lemma~\ref{packing}(1) applies.
Suppose first that the matrices have a common invariant line.
In triangular coordinates let $x_A,y_A$ be the logarithms of
the moduli of the first and second diagonal entries. Their convex
hull in $\R^2$ does not meet the open negative quadrant. Otherwise
we could use rational coefficients in a convex combination to
obtain a word with both eigenvalues of modulus less than one.
A power of this word would satisfy \eqref{contract}.
By separation there exists $\lambda\in[0,1]$ such that
\[
       w(A)=\lambda x_A+(1-\lambda)y_A\ge0
                      \quad\text{for all }A\in\A .
\]
Applying \eqref{shorten} on the common line and to a vector off
it, we obtain $x_A<0$ and $y_B<0$ for some letters $A,B$,
respectively. Hence $0<\lambda<1$.

If a sequence of nonempty products tends to $I$, the sums of
the weights along these words tend to zero. By finiteness, all
sufficiently late words consist of letters of weight zero. Replace
each such letter by $A/\sqrt{|\det A|}$. The new products still
tend to $I$, and the new family has a common invariant line.
It cannot satisfy \eqref{compact}. Indeed, for any product of
zero-weight letters with diagonal logarithms $x,y$ we have
\[
           x=(1-\lambda)(x-y),\qquad y=-\lambda(x-y).
\]
Bounds on the normalized partial products and their inverses
bound $x-y$, and hence the removed factors $\exp((x+y)/2)$
and their reciprocals. This would give \eqref{compact} for the
original family. We have a contradiction to Lemma~\ref{affine}.

Suppose now that $\A$ is irreducible, i.e., there is no common
invariant real line. Put $\HH=G\cap\GL_2(\R)$. Since
\eqref{contract} fails, every element of $\HH$, as well as every
one of its powers, has norm at least one. Its spectral radius is
therefore at least one. If products approach $I$, their normalized
differences from $I$ give rise to one-parameter semigroups in
$\HH$. The following lemma restricts the possible limits.

\begin{lemma}\label{tangent}
Suppose that $\A$ is irreducible, $|\det D|<1$ for some
$D\in\A$, \eqref{contract} fails and \eqref{shorten} holds.
If $\exp(tX)\in\HH$ for every $t\ge0$, then $X$ is a scalar
matrix.
\end{lemma}
\begin{proof}
The eigenvalues of $D$ are real and satisfy
$|\lambda|\ge1>|\mu|$, $|\lambda\mu|<1$. Let $e$ be an eigenvector
for $\lambda$ and $L$ the other eigenline. No $H\in\HH$ maps
$e$ into $L$. Otherwise in this eigenbasis $H_{11}=0$, so that
\[
 \tr(D^nH)=\mu^n H_{22}\longrightarrow0,\qquad
 \det(D^nH)\longrightarrow0 .
\]
Both eigenvalues would tend to zero, contrary to the spectral
radius bound for $D^nH\in\HH$.
We claim that $\{B^{-1}L:B\in\Gm\}$ is dense in $\PP$.
Fix a unit vector $u$ and choose products $B_i$ such that
$B_i u\to0$. Passing to a subsequence, let
$B_i/\norm{B_i}\to S$. Since $\norm{B_i}\ge1$, we have
$Su=0$ and $\norm S=1$. Hence $S$ has rank one and
$\ker S=\R u$. By irreducibility some $C\in\Gm$ satisfies
$\operatorname{im}(CS)\ne L$. Every limit of unit representatives
of $(CB_i)^{-1}L$ belongs to $\ker(CS)$, proving the claim.

For any $Q\in\Gm$, the curve $[\exp(tX)Qe]$, $t\ge0$, misses
this dense set. Indeed an intersection would give an element
$B\exp(tX)Q$ of $\HH$ mapping $e$ into $L$. Every nonconstant
continuous curve in a circle contains an open arc. Thus the curve
is constant, and differentiation at zero shows that $Qe$ spans
an eigenline of $X$. The orbit of $[e]$ is infinite. If it were
finite, $D$ would permute it and the only possible points would
be $[e]$ and $L$. The latter is excluded by the first paragraph,
and the former alone contradicts irreducibility. Since a nonscalar
planar matrix has at most two real eigenlines, the lemma follows.
\end{proof}

\begin{proposition}\label{isolation}
Assume that $\A$ is irreducible and that some generator decreases
area. If \eqref{shorten} holds, no product contracts uniformly
and no law has relatively compact products, then $I$ is isolated.
\end{proposition}
\begin{proof}
Let $H_j\in\HH\setminus\{I\}$ tend to $I$ and put
$r_j=\norm{H_j-I}$. For each subsequential limit $X$ of
$(H_j-I)/r_j$ we have, along the corresponding subsequence,
\[
              H_j^{\lfloor t/r_j\rfloor}\longrightarrow\exp(tX)
                   \quad(t\ge0).
\]
Lemma~\ref{tangent} gives $X=I$ or $X=-I$. The latter is
impossible since $\HH$ contains no contraction. Consequently
\begin{equation}\label{scalar}
              \frac{H_j-I}{\norm{H_j-I}}\longrightarrow I .
\end{equation}
Call $A\in\HH$ a unit if $A^{-1}\in\HH$. No sequence of units
different from $I$ tends to $I$, since taking inverses would
give the limit $-I$ in \eqref{scalar}.

Fix a generator $A$ which is a unit. We claim that every element
of $\HH$ sufficiently close to $I$ commutes with $A$. If the two
eigenvalues of $A$ have the same modulus, this modulus must be one,
by applying the spectral radius bound to $A$ and $A^{-1}$.
Bounded powers of a generator with both eigenvalue moduli one
would give \eqref{compact}. Thus $A$ has either two real eigenvalues
of different moduli or a nontrivial real Jordan block. In either
case, if $Y$ does not commute with $A$, the matrices $A^nYA^{-n}$
are unbounded for $n\in\mathbb Z$. In the first case an
off-diagonal entry grows exponentially in one direction. In the
second the entries are polynomials in $n$ and cannot all be constant.
If the claim were false, take $H_j$ as above not commuting with
$A$. Starting from $H_j-I$, conjugate by successive powers in
a direction of unbounded growth. Stop the first time the norm
reaches $\sqrt{r_j}$. The resulting matrix $Y_j$ satisfies
\[
 \sqrt{r_j}\le\norm{Y_j}\le\norm A\norm{A^{-1}}\sqrt{r_j},
 \qquad |\tr Y_j|=|\tr(H_j-I)|\le 2r_j .
\]
But $I+Y_j\in\HH$, so $\tr(Y_j/\norm{Y_j})$ tends to two by
\eqref{scalar}, a contradiction.

Suppose now that products of nonempty words tend to $I$. None
equals $I$, since repetition would give \eqref{compact}. For large
indices the products are nonunits and commute with every unit
generator, of which there are only finitely many. Move the initial
string of unit generators in chronological order to the end.
If the product is $H=QP$, where $P$ is this initial product, then
the new product is $PQ=PHP^{-1}=H$. The first letter is now a
nonunit. Passing to a subsequence we may take it to be a fixed
letter $B$. The remaining products $HB^{-1}$ tend to $B^{-1}$,
so $B$ is a unit. This contradiction proves the proposition.
\end{proof}

We have proved \eqref{count} under both hypotheses of
Theorem~\ref{returns}. We have also shown that if $I$ is not
isolated, then $|\det A|\ge1$ for every $A$, and $\A_0$ is
nonempty and has a common invariant interval.

\subsection{Proof of Theorem~\ref{returns}}\label{structure}

\begin{proof}
If $I$ is isolated, Lemma~\ref{packing} gives the asserted polynomial
bounds for $\NN(n,R)$, and hence (4) implies (2). Assume (2).
We show that a pair of \emph{generators} satisfies \eqref{flip}.
By Section~\ref{mixed} we may use the coordinates of
Lemma~\ref{cone} for $\A_0$. All sufficiently close products
use only letters in $\A_0$. Make the entries nonnegative by
changing signs as before. For a product close to $I$ the total
sign is positive. Work in the new coordinates, since conjugation
changes the distance from $I$ by at most a fixed factor in either
direction.
Let $\e=\norm{P(w)-I}$ be sufficiently small. It is positive
since \eqref{compact} fails. Starting at $(1,1)^{\mathsf t}$,
write $q=xy$ and $z=\frac12\log(x/y)$ at each time. By
\eqref{gain} and the final position we have $1\le q\le1+C\e$
along the whole word. Each nondiagonal step increases $q$ by
at least $c_0 q e^{-2|z|}$. Thus at its input
\begin{equation}\label{outside}
       |z|\ge L_\e=\tfrac12\log(1/\e)-C_1 .
\end{equation}
Since $z$ is initially zero, the first letter must be diagonal.
Choose the order of the axes as in Lemma~\ref{cone}. Every diagonal
step increases $z$ by at least a fixed positive number. As the final
value of $z$ is $O(\e)$, the word must contain a nondiagonal letter.

Consider a nondiagonal step
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
with $z\ge L_\e$. The term $acx^2$ in \eqref{gain} forces $ac=0$
by finiteness. If $c=0$, then $z'=z+O(1)$ and the determinant
is positive. If $a=0$, then $z'=-z+O(1)$ and the determinant is
negative. In the latter case the first axis is mapped to the
second. For $z\le-L_\e$ the term $bdy^2$ gives $bd=0$ and the
same assertions hold with the axes interchanged. Thus
$|z'|\ge L_\e-C_2$ at the output, and a nondiagonal letter
changes the sign of $z$ exactly when it reverses orientation.
The first nondiagonal step starts with positive $z$, and the last
one ends with negative $z$, since the final value is $O(\e)$
and the diagonal steps increase $z$. The first change from positive
to negative must occur at a single nondiagonal letter $J$.
Together with any diagonal generator in $\A_0$, it gives
\eqref{flip}. This proves \textup{(1)}.

Still assuming \textup{(2)}, let $D,J$ be any pair satisfying
\eqref{flip}. Iteration by $D$ of a point in the common interval
other than $D^-$ shows that $D^+$ belongs to the interval. Hence so does
$D^-=JD^+$. The latter cannot be interior, since the complement
of the interval is invariant under $D^{-1}$ and its points tend
under backward iteration to $D^-$. Also $D^+$ cannot be interior,
since $J$ is an open map taking $D^+$ to the boundary. Thus the
generators $D$ in \eqref{flip} are diagonal in these coordinates,
up to sign. Conversely, the reversing letter at the first change
of sign works for every diagonal generator. In particular the
bound $\gamma$ applies to every diagonal increment of $z$.

Return to the word in \eqref{outside}. Its determinant is positive. Hence the number
of changes of sign at nondiagonal steps is even. In the list of
input and output signs of these steps, the first sign is positive
and the last is negative. There must therefore be a diagonal run
between two such steps going from negative to positive. Its
displacement in $z$ is at least $2L_\e-O(1)$. The initial and
final diagonal runs each have displacement at least $L_\e-O(1)$.
These three runs are disjoint. Since no diagonal step increases
$z$ by more than $\gamma$, we obtain
\[
         \gamma |w|\ge 4L_\e-O(1)=2\log(1/\e)-O(1).
\]
This proves the lower bound in \eqref{identity}.

Conversely, suppose that $D,J\in\A$ satisfy \eqref{flip}. We
do not yet know that the generators in $\A_0$ have a common
invariant interval. In an eigenbasis of $D$,
the upper left entry of $J$ is zero and its off-diagonal entries
have product one. By a diagonal change of basis and multiplication
by signs we can write
\begin{equation}\label{block}
 \begin{split}
 D&=\diag(e^\lambda,e^{-\lambda}),\qquad
 J=\begin{pmatrix}0&1\\1&d\end{pmatrix},\\
 B_m&=D^mJD^m=\begin{pmatrix}0&1\\1&d e^{-2m\lambda}\end{pmatrix},
       \qquad \lambda=\log\rho(D).
 \end{split}
\end{equation}
Here $d$ may have either sign and $d\ne0$, since otherwise
$J^2=I$. The square of $B_m$ is unchanged by the sign choices.
For $\delta=d e^{-2m\lambda}$ it is
\[
                 B_m^2=\begin{pmatrix}1&\delta\\
                                       \delta&1+\delta^2\end{pmatrix}.
\]
This proves \textup{(2)} directly from \textup{(1)}. In particular
the preceding reduction to a common interval now applies.
Taking $\lambda=\gamma$ and $m=\lfloor(n-2)/4\rfloor$ gives
the upper bound in \eqref{identity} since the square uses
$4m+2$ letters. The finitely many small lengths are absorbed
in the constants.

For $j\ge1$ put $m_j=\lceil\log(j+1)/\lambda\rceil$. Concatenate
the words in \eqref{block} with $m=m_j$ in their natural order.
The norms of the products at the ends of the words are bounded,
since
\[
           \prod_{j=1}^{\infty}(1+|d| e^{-2m_j\lambda})<\infty .
\]
At distance $l$ from the nearer end of word $j$, the norm is at
most $C e^{\lambda l}$. For the first half this follows by
multiplying from the beginning, and for the second by inverting
the remaining diagonal factors from the end. The constant includes
the fixed change of basis. It follows that at least
$c\min\{\log R,2m_j+1\}$ visits occur in each complete word for
$R\ge R_0$ with $R_0$ sufficiently large.
Every word started by time $n$ has length at most $C\log(2n)$,
and for large $n$ the complete words occupy at least $n/2$ steps.
Summing the last estimate gives \eqref{lower}, with the same
sequence for all $R$ and $n$. We can increase $R_0$ to cover the
finitely many remaining $n$. We have proved \textup{(3)}, which
implies \textup{(4)}. Together with \eqref{count}, proved in
Section~\ref{mixed}, this gives the result.
\end{proof}

\section{Returns at prescribed times}\label{occupationproof}

In this and the next section suppose that $|\det A|\ge1$ for
all $A\in\A$ and that every law has unbounded partial products.
If no pair satisfies \eqref{flip}, Theorem~\ref{returns} yields
$\NN(n,R)\le CR^2$. In particular, $n\le C\max\{2,B(n)\}^2$,
which proves the first assertion of Theorem~\ref{peak}.
Henceforth assume that such a pair exists. By Section~\ref{mixed}
the matrices in $\A_0$ have a common invariant interval.
In its coordinates the diagonal letters, up to sign, are
$\diag(e^s,e^{-s})$, with $\alpha\le s\le\gamma$. The two
endpoints of this range are attained, since the reversing letter
taking the first axis to the second works for every diagonal
generator. A matrix outside $\A_0$ need not preserve the interval.
Consequently the coordinates of the image of a positive vector
may have opposite signs even if all the subsequent matrices belong
to $\A_0$. In place of the product of these coordinates in
\eqref{gain} we use the inner product of the two rows. Let
$\Delta_j=|\det P_j|$ and denote the rows of $P_j/\sqrt{\Delta_j}$
in the above coordinates by $\xi$ and $\eta$. Write
\[
 X=\norm{\xi},\qquad Y=\norm{\eta},\qquad
 h=\langle\xi,\eta\rangle,\qquad
 u=\tfrac12\arsinh h,\qquad z=\tfrac12\log(X/Y).
\]
Primes denote the values after the next multiplication.
All visit counts and norms of $P_j$ are still taken in the
original coordinates.

\begin{lemma}\label{rows}
At every time $j$ we have
\begin{equation}\label{rowid}
 XY=\sqrt{1+h^2}=\cosh(2u),\qquad
 \log\norm{P_j}=\tfrac12\log\Delta_j+|u|+|z|+O(1).
\end{equation}
At a diagonal step of $\A_0$, $h'=h$ and
$\alpha\le z'-z\le\gamma$. At any nondiagonal step of $\A_0$,
\begin{equation}\label{rowgain}
 h'-h\ge c_0\min(X,Y)^2,\qquad u'-u\ge c_1 e^{-2|z|},
\end{equation}
where $c_0,c_1>0$ are independent of the preceding product.
\end{lemma}
\begin{proof}
Since $\norm{\xi}^2\norm{\eta}^2-\langle\xi,\eta\rangle^2=1$,
we have $XY=\cosh(2u)$. The norm of the normalized matrix in this
basis is between $\max(X,Y)$ and $\sqrt2\max(X,Y)$. Substituting
$\max(X,Y)=e^{|z|}\sqrt{\cosh(2u)}$ and returning to the original
coordinates give \eqref{rowid}. A diagonal step multiplies the row
lengths by $e^s$ and $e^{-s}$, respectively, and preserves $h$.

Take a nondiagonal letter with nonnegative representative
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$.
Its overall sign has no effect on the inner product. We have
\[
 h'-h=acX^2+bdY^2+(ad+bc-1)h .
\]
To allow for $h<0$, observe that $ad+bc-1=2\min(ad,bc)$,
since $|ad-bc|=1$. When $ad,bc>0$, we have $|h|\le XY$ and
$2\sqrt{abcd}\,XY\le acX^2+bdY^2$. It follows that
\[
  2\min(ad,bc)|h|
   \le \sqrt{\frac{\min(ad,bc)}{\max(ad,bc)}}\,(acX^2+bdY^2).
\]
The coefficient is strictly less than one. If one of $ad,bc$
vanishes, the last term in the formula for $h'-h$ is zero and
at least one of $ac,bd$ is positive, since antidiagonal letters
are excluded. Finiteness gives the first inequality in
\eqref{rowgain}. Now $\min(X,Y)^2=\cosh(2u)e^{-2|z|}$.
If $u'-u\le1$, the mean value theorem gives
\[
 h'-h\le 2e^2\cosh(2u)(u'-u),
\]
using $\cosh(2u+2t)\le e^2\cosh(2u)$ for $0\le t\le1$. This
proves the second inequality. If $u'-u>1$, it holds with
$c_1\le1$.
\end{proof}

\subsection{Proof of the criterion}\label{prescribed}

\begin{proof}[Proof of Theorem~\ref{schedule}]
Suppose that $\norm{P_t(\omega)}\le R$ for all $t\in\tau$. Then
\eqref{flip} holds by Theorem~\ref{returns}. Since the absolute
determinant is nondecreasing and is at most $R^2$ at arbitrarily
large times, only finitely many letters outside $\A_0$ occur.
After the last of them, $h$ is nondecreasing by Lemma~\ref{rows}
and bounded at the times in $\tau$. Its total increase is finite.

Let $s<t$ be two such times and put $g=t-s$. A diagonal run
between them has length at most $2\log R/\alpha$ if it fills
the gap, by applying the spectral radius bound to $P_tP_s^{-1}$.
Otherwise let $a$ and $b$ be the numbers of diagonal letters
before the first and after the last nondiagonal letter in the gap.
The normalized row norms just before the first nondiagonal letter
are at most $C_R e^{\gamma a}$. Going backwards from $t$, they
are at most $C_R e^{\gamma b}$ just before the last such letter,
since we invert only one further generator. Their product is at
least one. Applying \eqref{rowgain} at the nearer end, we get
\begin{equation}\label{gapcost}
    h_t-h_s\ge c_R e^{-2\gamma\min(a,b)}
              \ge c_R e^{-\gamma g}.
\end{equation}
This holds also when there is only one nondiagonal letter.

We must bound the sum over all pairs of observation times, including
overlapping gaps. Choose an integer $l>2\log R/\alpha+1$ and,
for each sufficiently large $s\in\tau$, let $t(s)=\min(\tau\cap
[s+l,\infty))$. Any unit step $(j,j+1]$ belongs to at most $l$
intervals $(s,t(s)]$.
Indeed, if $s_0$ is the earliest such starting point, every other
one is less than $s_0+l$, by minimality of $t(s_0)$. Thus
$\sum_s(h_{t(s)}-h_s)<\infty$. The contribution of each $s$ to
\eqref{energy} is at most
$e^{-\gamma(t(s)-s)}/(1-e^{-\gamma})$. This proves necessity.

Conversely, assume \eqref{energy} and \eqref{flip}. Only finitely
many pairs can have separation in $[l,2l]$. After discarding them,
group consecutive times with gaps less than $l$. Every group has
diameter less than $l$, for otherwise the first crossing of distance
$l$ from its start would give an excluded pair. Write $r_i$ for
the first times of the groups. Then
\begin{equation}\label{groups}
 d_i=r_{i+1}-r_i\longrightarrow\infty,\qquad
                \sum_i e^{-\gamma d_i}<\infty .
\end{equation}
Indeed consecutive representatives are at least $l$ apart, and
their pairs occur in \eqref{energy}. Conversely, if $g_i\to\infty$,
then $\sum_{j>i}e^{-\gamma(t_j-t_i)}\le
e^{-\gamma g_i}/(1-e^{-\gamma})$, and all sufficiently late
consecutive pairs are counted. This also proves the last assertion.
Choose $D,J$ in \eqref{block} with $\lambda=\gamma$. Adjust $r_i$
to $s_i\in\{r_i,r_i+1\}$ so that the parities of the $s_i$
alternate. Starting at $s_1$ after any initial word of that length,
use $B_{m_i}$ in each successive gap, with
$2m_i+1=s_{i+1}-s_i$. In the fixed basis of \eqref{block} its
distance, up to sign, from
$S=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
is at most $C e^{-\gamma d_i}$. The products at the adjusted times
and their inverses are bounded, by \eqref{groups} and absolute
determinant one for the blocks. Each given time is within $l+1$
steps of an adjusted time, except for finitely many initial times.
The norms of the letters and their inverses are uniformly bounded,
so the products are bounded at all the prescribed times.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{density}]
Put $q=1+\lfloor1/(\gamma c)\rfloor$. Keeping every $q$th time
gives a convergent series since $\gamma cq>1$. If $q=1$ this
already proves the assertion. Otherwise fix a law and a ball and
let $I$ be the set of observation indices at which the product is
in the ball. If $I$ is infinite, the successive retained gaps
satisfy the series test. For each $i\in I$ followed by another visit
within $q-1$ indices, the corresponding summand is at least
$C i^{-\gamma c(q-1)}\ge C/i$. Such indices have density zero,
since their reciprocal sum converges. All other successive visits
are separated by at least $q$ indices, giving upper density at most
$1/q$. The law constructed for every $q$th observation attains the
bound also in lower density.
\end{proof}

For the application to mean Li--Yorke chaos, suppose that a
word of fixed length $b$ is inserted at time $s_i$. Starting at
$s_i+b$, choose the subsequent offsets
in $\{0,1\}$ anew to alternate parities. For large $i$ the first
gap is long enough. At all subsequent adjusted times the products
of the inserted blocks alone differ, up to sign, from the
corresponding powers of $S$ by at most
\begin{equation}\label{tailerror}
   \exp\left(C e^{\gamma b}\sum_{j\ge i}e^{-\gamma d_j}\right)-1.
\end{equation}
Indeed, shifting the starting time shortens the first gap by $b$
and multiplies its error bound by $e^{\gamma b}$. Expanding about
the orthogonal factors gives \eqref{tailerror}. As $S^2=I$, any
even number of sufficiently late blocks has product arbitrarily
close to $\pm I$. At the given times in the intervening groups the
products of the insertion and their inverses have a bound independent
of $b$, provided the right hand side of \eqref{tailerror} is below
$1/2$. This follows from the fixed distance $l+1$ to the adjusted
times. The starting and ending groups can be left out.

\section{Occupation of growing balls and optimal growth}\label{rates}

Under the assumptions of Theorem~\ref{peak}, let the radius of the
ball be $n^\theta$. We determine the limiting proportion of visits
by first considering continuous functions of the logarithm of the norm.

\begin{theorem}\label{occupation}
Suppose that $|\det A|\ge1$ for every $A\in\A$ and
every law has unbounded partial products. If a pair of generators
satisfies \eqref{flip}, then for $\theta\ge0$,
\[
 \lim_{n\to\infty}\frac{\NN(n,n^\theta)}{n}=
 \begin{cases}
 \displaystyle\frac{2\theta/\alpha}
 {2\theta/\alpha+(1-2\theta)/\gamma},&0\le\theta\le1/2,\\[6pt]
 1,&\theta>1/2 .
 \end{cases}
\]
More generally, if \eqref{flip} holds and $\psi$ is a bounded
continuous nonincreasing function on $[0,\infty)$, then
\begin{align}
 &\lim_{n\to\infty}\max_{w\in\A^n}\frac1n\sum_{j=1}^n
           \psi\left(\frac{\log\norm{P_j(w)}}{\log n}\right)\notag\\
 &\qquad=\max_{0\le r\le1/2}
 \frac{\alpha^{-1}\int_0^r\psi(t)\,dt+
             \gamma^{-1}\int_r^{1/2}\psi(t)\,dt}
      {r/\alpha+(1/2-r)/\gamma} .                       \label{reward}
\end{align}
If \eqref{flip} fails, then $\NN(n,n^\theta)/n\to0$ for
$0\le\theta<1/2$.
\end{theorem}

For Example~\ref{basic} this proportion reduces to $\min\{2\theta,1\}$.
If $\alpha<\gamma$, one can spend more time in the ball by using
the slower diagonal matrix near the two ends of a returning word
and the faster one in the middle. The maximum in \eqref{reward}
determines where to change from one to the other.

\begin{proof}
When \eqref{flip} fails, $\NN(n,n^\theta)\le C n^{2\theta}$ for
$\theta<1/2$ by Theorem~\ref{returns}, increasing $C$ if necessary.
Suppose that \eqref{flip} holds and put $L=\log n$ and
$\phi=(\psi-\psi(1/2))_+$. As $\psi\le\psi(1/2)+\phi$ with
equality on $[0,1/2]$, it suffices for the upper estimate to
consider $\phi$. It vanishes at positions where the norm exceeds
$\sqrt n$. Fix an arbitrary word of length $n$ with at least one
position of norm at most $\sqrt n$. Up to its last position of norm
at most $\sqrt n$, there are at most $C L$ letters increasing
absolute area. Indeed, $\Delta_j$ is nondecreasing and at that
position $\Delta_j\le n$. In each interval of constant $\Delta_j$
retain only the portion from the first to the last position
of norm at most $\sqrt n$, if any. Over each retained portion $u$
is nondecreasing by Lemma~\ref{rows} and the two endpoint values
are $O(L)$ in modulus by \eqref{rowid}. Thus the sum of the
variations of $u$ over all the portions is $O(L^2)$.
Fix $0<\e<1/8$. In the retained portions mark each nondiagonal
step at whose input $|z|\le(1/2-\e)L$, and each one for which
$u'-u>1$. By \eqref{rowgain} their total number is
$O(L^2 n^{1-2\e})$. For every other nondiagonal step, both input
and output satisfy $|z|>aL$ for large $n$, where $a=1/2-2\e$.
In fact, the logarithm of the norm changes by a bounded amount at
one step, by invertibility and finiteness. Since $0\le u'-u\le1$,
\eqref{rowid} bounds the change of $|z|$ by a constant.

Delete the marked steps. This leaves at most
$O(L^2 n^{1-2\e}+L)$ pieces. Within a piece every visit to
$-aL<z<aL$ belongs to a run of diagonal letters. Any such run
bounded on both sides by unmarked nondiagonal steps has endpoints
outside this interval. Since $z$ increases on the run, it must
cross the entire interval if it enters it. Only the first and
last runs of a piece can give incomplete crossings. Each spends
at most $2aL/\alpha+1$ positions inside. Thus the total number
of positions lost by discarding the incomplete crossings inside
the interval, the marked steps and the endpoints of the pieces
is at most
\[
                  O(L^3 n^{1-2\e}+L^2)=o(n).
\]
For every position outside the interval, \eqref{rowid} bounds
its contribution by $\phi(a-C/L)$ for a fixed $C$.

On a complete crossing change variables to $t=z/L$. Denote by
$v(t)$ the reciprocal of the diagonal increment $s$ on the interval
of length $s/L$ traversed in one step. Thus each step has the
same weight $\int v(t)\,dt=1/L$, and $1/\gamma\le v\le1/\alpha$.
The number of steps is comparable to $L$. By \eqref{rowid} and
the monotonicity and uniform continuity of $\phi$, its average on
the crossing is at most
\[
 \frac{\int_{-a}^a\phi(|t|)v(t)\,dt}{\int_{-a}^a v(t)\,dt}+o(1).
\]
Indeed $\log\norm{P_j}\ge |z|-C$, the mesh is at most $\gamma/L$,
and the two end intervals affect only a bounded number of steps.
The error is uniform over all crossings.
Let $m$ denote the last quotient. Then
$\int_{-a}^a(\phi(|t|)-m)v(t)\,dt=0$. Replacing $v$ by
$1/\alpha$ where $\phi(|t|)>m$ and by $1/\gamma$ where
$\phi(|t|)<m$ makes this integral nonnegative. The denominator
stays positive, so the new quotient is at least $m$. Either
choice is possible on the level set. Since $\phi$ is nonincreasing,
we may take $1/\alpha$ on a central interval $[-r,r]$ and
$1/\gamma$ elsewhere. Denote by $A(a)$ the maximum over $0\le r\le a$
of the resulting quotient. Combining the estimates for the
crossings and the other positions gives
\[
 \frac1n\sum_{j=1}^n\phi\left(\frac{\log\norm{P_j}}{L}\right)
 \le\max\{A(a),\phi(a-C/L)\}+o(1).
\]
For fixed $\e$ this estimate is uniform in the word. Take the
maximum and then the upper limit as $n\to\infty$. Letting
$\e\downarrow0$, we have $\phi(a)\to0$ and $A(a)\to A(1/2)$.
For the latter limit one can write $r=at$, $0\le t\le1$, and
use uniform continuity and the lower bound $a/\gamma$ for the
denominator on the positive half of the interval. Adding
$\psi(1/2)$ proves the upper bound in \eqref{reward}.

To obtain the reverse inequality, fix $0\le r\le1/2$ and put
\[
        l=\lfloor rL/\alpha\rfloor,\qquad
        m=\lfloor(1/2-r)L/\gamma\rfloor .
\]
Use $l$ copies of a diagonal generator of speed $\alpha$, followed
by $m$ copies of one of speed $\gamma$. Then use a letter $J$
as in \eqref{flip} and repeat the diagonal letters in reverse
order. Both diagonal generators use the same axes, by
Section~\ref{structure}. With one fixed rescaling of these axes
as in \eqref{block}, the product of this word is, up to sign,
\[
       \begin{pmatrix}0&1\\1&d e^{-2s}\end{pmatrix},
             \qquad s=l\alpha+m\gamma=L/2+O(1).
\]
Repeat the word to length $n$, stopping in the last copy if
necessary. Each complete copy has norm at most $1+C/n$ in these
coordinates and absolute determinant one. The products at all
the ends of the copies and their inverses are therefore uniformly
bounded.

In the first half of a copy the log norm differs by $O(1)$
from the accumulated diagonal displacement. In the second half
it differs by $O(1)$ from the displacement still to be traversed.
For this assertion multiply the product at the right endpoint
on the left by the inverse of the remaining diagonal product.
In either case use
$\norm A/\norm{Q^{-1}}\le\norm{AQ}\le\norm A\norm Q$
for the corresponding endpoint $Q$. The single middle letter
has proportion $O(1/L)$ and the incomplete copy has length $O(L)$.
The two Riemann sums thus give the quotient in \eqref{reward}
at $r$. Maximizing over $r$ proves \eqref{reward}.

Finally, approximate the indicator of $[0,\theta]$ from above
and below by continuous nonincreasing functions. For $\theta=0$
take the lower function to be zero. The probability densities
in the quotients in \eqref{reward} are bounded by $2\gamma/\alpha$
uniformly in $r$. Hence the approximation errors on the right
tend to zero uniformly. For $0\le\theta\le1/2$ the maximum occurs
at $r=\theta$. Up to this point increasing $r$ adds the same
nonnegative quantity to numerator and denominator, and afterwards
it adds only to the denominator. Substitution gives the asserted
formula. For $\theta>1/2$ the quotient for the indicator is one.
\end{proof}

\subsection{Growth along a single switching law}\label{growth}

\begin{proof}[Proof of Theorem~\ref{peak}]
The case of no infinite returns was dealt with at the beginning of
Section~\ref{occupationproof}. Suppose that infinite returns are
possible, so that \eqref{flip} holds by Theorem~\ref{returns}.
The estimate required for an infinite sequence concerns all
successive maxima of the \emph{same} word. For a word of length
$n$ put
\[
                 H_j=\max\Big\{2,\max_{0\le i\le j}\norm{P_i}\Big\}.
\]
The following estimate holds with $C$ independent of $n$ and of the word.
\begin{equation}\label{cost}
                 \sum_{j=1}^n\frac1{H_j^2\log H_j}\le C .
\end{equation}

Consider a nondiagonal step in $\A_0$ with input time $i$.
Use the notation of Lemma~\ref{rows} and write $\Delta=\Delta_i$.
Since $\max(X,Y)\le C H_i/\sqrt{\Delta}$, we have
\[
 h'-h\ge c_0\frac{1+h^2}{\max(X,Y)^2}
         \ge c\,\frac{\Delta}{H_i^2}(1+h^2),\qquad
 |h|\le C_0 H_i^2/\Delta .
\]
The factor $1+h^2$ permits summation even if $h$ is very large
in absolute value. Indeed, put $q=c\Delta/H_i^2$. Then both
$q$ and $q|h|$ are bounded.
For $0\le t\le q(1+h^2)$ it follows that $|h+t|\le C(1+|h|)$.
Thus
\[
 \arctan h'-\arctan h
 \ge \int_0^{q(1+h^2)}\frac{dt}{1+(h+t)^2}
 \ge c'\frac{\Delta}{H_i^2}.
\]
The diagonal steps in $\A_0$ preserve $h$. On any maximal segment
of constant absolute determinant $\Delta$, the sum of $H_i^{-2}$
over the nondiagonal inputs is therefore at most $C/\Delta$.
If any letter increases area, the ratio of consecutive distinct
values of $\Delta$ is at least $\min_{A\in\A\setminus\A_0}|\det A|>1$.
The inputs of steps increasing area also satisfy
$H_i^{-2}\le1/\Delta_i$, and there is at most one such step
for each value of $\Delta_i$. Consequently
\begin{equation}\label{charges}
       \sum_{\substack{0\le i<n\\ A_{i+1}\ \text{is not a diagonal
                     letter of }\A_0}} H_i^{-2}\le C .
\end{equation}

Let a maximal run of diagonal letters of $\A_0$ start just
after time $i$. After $l$ steps of this run,
\[
    e^{\alpha l}\le\rho(P_{i+l}P_i^{-1})
      \le\norm{P_{i+l}}\norm{P_i^{-1}}\le H_{i+l}H_i .
\]
Put $k=\lceil 2\log H_i/\alpha\rceil$. The first $k$ terms of
the run in \eqref{cost}, or the whole run if shorter, contribute
at most $k/(H_i^2\log H_i)\le C H_i^{-2}$. The remaining terms
contribute at most
\[
       \frac{H_i^2}{\log 2}\sum_{l>k}e^{-2\alpha l}
                     \le C H_i^{-2}.
\]
If $i>0$, then $i-1$ occurs in \eqref{charges} and
$H_i^{-2}\le H_{i-1}^{-2}$. Each index there accounts for its
own step and at most one following run. For the initial run
use $H_0=2$. This proves \eqref{cost}.

By \eqref{cost}, $H_n^2\log H_n\ge c n$. If $H_n\le\sqrt n$,
then $\log H_n\le\frac12\log n$, and otherwise we already have
the desired lower bound. For large $n$ this bound exceeds two.
Taking the minimum over the words gives
$B(n)\ge c'\sqrt{n/\log(2n)}$.
For the opposite inequality repeat the word in \eqref{block}
with $m$ chosen so that $e^{2\lambda m}\asymp n/\log(2n)$.
There are $O(n/\log(2n))$ complete copies. The product of the
bounds $1+|d|e^{-2\lambda m}$ is bounded independently of $n$.
The norm within each copy is at most $C e^{\lambda m}$, by the
estimate from the nearer endpoint used in Section~\ref{structure}.
For a last incomplete copy we can first complete it and apply
the same estimate. This proves the assertion for $B(n)$.

Suppose that $\norm{P_j(\omega)}=O(f(j))$. Since $f$ is
nondecreasing and $f\ge2$, we have $H_j\le C f(j)$ and
$\log H_j\le C'\log f(j)$. Necessity follows from
\eqref{cost} by letting $n\to\infty$.
Conversely, suppose that the series converges. Starting with
$s_1=1$, use the successive words in \eqref{block} with
\[
 m_i=\left\lceil\frac{\log f(s_i)}{\lambda}\right\rceil,
       \qquad s_{i+1}=s_i+2m_i+1 .
\]
To bound the products at the ends of the words, we need
$\sum_i f(s_i)^{-2}<\infty$. No bound on $f(j+1)/f(j)$ is assumed.
If $f(j)<2f(s_i)$ throughout $s_i\le j<s_{i+1}$, then
\[
 \sum_{j=s_i}^{s_{i+1}-1}\frac1{f(j)^2\log f(j)}
       \ge\frac{2m_i+1}{4 f(s_i)^2\log(2f(s_i))}
       \ge \frac{c}{f(s_i)^2}.
\]
For the remaining indices $i$ the values $f(s_i)$ at least
double along this subsequence. Indeed the next such word starts
after a value of $f$ at least $2f(s_i)$. Thus their contribution
is summable as well.
The norms at the ends of the words are bounded by a fixed multiple
of $\prod_i(1+|d|f(s_i)^{-2})$. At any time $s_i\le j<s_{i+1}$
we therefore have
$\norm{P_j}\le C e^{\lambda m_i}\le C' f(s_i)\le C'f(j)$.
This proves sufficiency and gives the required infinite returns.
\end{proof}

\section{Common switching laws}\label{chaos}

Dai et al.\ proved that the laws satisfying \eqref{fiber} form
a residual set if there are products $V,W$ which
satisfy $\norm V<1<m(W)$ (see \citep[Theorem~1.2]{dai13} and
\citep[Theorem~1.3]{dai17}).
For a bounded linear operator on a Banach space, Bernardes, Bonilla
and Peris \citep[Theorem~5]{bernardes} characterized mean Li--Yorke
chaos in terms of an absolutely mean irregular vector. For a
sequence of operators, Li, Wang and Zhao \citep[Proposition~3.6
in the preprint]{li} showed that one mean Li--Yorke pair suffices
for the existence of an uncountable mean scrambled set. Indeed one
can take the line spanned by the difference of the two points.
For the whole plane, the law must work also for the vectors
outside this line. In ordinary time we have the following more
precise form of Theorem~\ref{observe}(1).

\begin{theorem}\label{chaosthm}
Assume that $\norm W\ge1$ for every $W\in\Gm$. Then the plane
is mean scrambled under some law for either one of the two metrics
if and only if there is a fiber-chaotic law and \eqref{compact}
holds. In this case a residual set of laws satisfies \eqref{four}
in ordinary time. If
\eqref{shorten} holds and \eqref{compact} fails, then for each
$\omega\in\Om$ there is a set $Z_\omega\subset\PP$ of Hausdorff
dimension zero such that
\[
      M_N(v)\longrightarrow\infty,\qquad T_N(v)\longrightarrow1
                      \quad\text{whenever }[v]\notin Z_\omega .
\]
\end{theorem}

\subsection{Extension of finite words}

In ordinary time we omit the superscript $\tau$ in the notation
for the means. To obtain the upper limit one for the truncated
mean, large values of the norm must occur with high frequency.
For a word $w$, a unit vector $u\in\T$ and integers $k\ge2$ and
$1\le N\le |w|$, let
\[
 F_N(u,k;w)=\frac1N\#\{1\le j\le N:\norm{P_j(w)u}>k\}.
\]
We omit $w$ when it is clear which word or law is being used.
For each of the inequalities
\begin{equation}\label{tests}
       \norm{P_Nu}<1/k,\qquad M_N(u)<1/k,\qquad
                  F_N(u,k)>1-1/k
\end{equation}
let us consider the set of laws for which, given any $u\in\T$,
there exists $N=N(u)\ge k$ satisfying that inequality. These sets
are open. In fact, the same $N$ can be used in a neighborhood of
$u$, since all the inequalities are strict, including those counted
in $F_N$. By compactness a finite number of these neighborhoods
cover $\T$. Every law agreeing with the given law up to the
largest of the corresponding times belongs to the same set.
Density is therefore equivalent to the possibility of extending
an arbitrary prefix to such a finite word.

If the sets corresponding to the last two inequalities are dense
for every $k$, their intersection over $k$ is residual by the
Baire category theorem, since $\Om$ is a compact metric space.
Every law in this intersection satisfies \eqref{four}. Indeed,
for $r>0$ we have
\[
 \begin{split}
 M_N(ru)&=rM_N(u),\qquad T_N(ru)\le M_N(ru),\\
 M_N(ru)&\ge rk F_N(u,k),\qquad T_N(ru)\ge F_N(u,k)
                                    \quad(rk\ge1).
 \end{split}
\]
In the same way the first and third inequalities give a
fiber-chaotic law. If the lower limit is zero for all nonzero
vectors under a given law, it remains zero when we append this
law to a prefix with product $P$. In fact $Pu\ne0$ for $u\in\T$,
and in the case of means the fixed initial sum divided by the
total number of observations tends to zero.

\begin{proposition}\label{large}
Suppose $\norm W\ge1$ for all $W\in\Gm$. If each nonzero vector
can be sent arbitrarily close to zero by products in $\Gm$,
the set corresponding to the last inequality in \eqref{tests}
is open and dense for each $k$. In particular, a residual set
of laws satisfies \eqref{four} in ordinary time if and only if
there exists a law for which $\liminf_N M_N(v)=0$ for all $v\ne0$.
\end{proposition}
\begin{proof}
Let $K\subsetneq\PP$ be compact. There is a nonscalar letter $A$,
since scalars of norm at least one cannot shorten a vector.
Choose a unit $u$ with $[u]\notin K$ which is not an eigenvector
of $A$. Let $B_i\in\Gm$ satisfy $B_i u\to0$. Then
$\norm{B_i}\to\infty$. Otherwise a bounded subsequence would have
a rank-one limit $y\otimes f$, where $(y\otimes f)v=f(v)y$.
The limit has norm at least one. By \eqref{shorten} choose $V$
with $\norm{Vy}\norm f<1$. Then $\norm{VB_i}<1$ for large $i$
on the subsequence, a contradiction.
Passing to a subsequence we have $B_i/\norm{B_i}\to S$ with
$\ker S=\R u$. Take $C=I$ if $\operatorname{im}S\ne\R u$,
and $C=A$ otherwise. Then $CS$ has eigenvalues $0$ and
$\tr(CS)\ne0$. Thus for large $i$ the two eigenvalues of
$CB_i/\norm{B_i}$ are real and simple. The eigenline for the
one tending to zero converges to $\R u$, since every limit of
unit eigenvectors lies in $\ker(CS)$. The other eigenvalue of
$CB_i$ tends to infinity in modulus. Fix an actual product
$CB_i$ for which the first line misses $K$ and the second
eigenvalue has modulus greater than one. On compact sets of
nonzero vectors directed in $K$, the coefficient of the second
eigenvector is bounded away from zero. Projecting along the first
eigenline bounds the norm below by a fixed multiple of the modulus
of this coefficient times the expanding eigenvalue modulus raised
to the number of repetitions. Hence repeated applications
of this word give uniform divergence at its ends and also at
intermediate times, since the finitely many prefix products are
invertible.

Cover $\PP$ by two proper closed arcs. Given a prescribed prefix,
apply the preceding argument to the image of the first arc under
its product. The images of the unit representatives form a compact
set disjoint from zero. Repeating the chosen word sufficiently
many times gives the third inequality on this arc. Use the
updated product to treat the second arc in the same way. Its
projective image is still proper, and the first observation time
is unchanged. This proves density. A common zero lower Euclidean
mean implies \eqref{shorten}, so the last assertion follows from
the finite word argument.
\end{proof}

It follows also that in the absence of a contracting product
a law with $\liminf_j\norm{P_jv}=0$ for every $v\ne0$ suffices
for the existence of a fiber-chaotic law. To pass from such small
values to small means we use relative compactness.

\begin{proposition}\label{wait}
Let $\A$ be any nonempty finite subset of $\GL_2(\R)$. If there
exists a fiber-chaotic law and \eqref{compact} holds, then for
each fixed $\tau$ a residual set of laws satisfies \eqref{four}.
Moreover, $\A$ admits a fiber-chaotic law if and only if for
$\A\cup\{I\}$ a residual set of laws satisfies \eqref{four} in
ordinary time.
\end{proposition}
\begin{proof}
Choose $\eta$ as in \eqref{compact} and a bound $H\ge1$ for
the norms of its products and their inverses. Given $\e>0$, choose
two terms $P_i,P_j$ of a convergent subsequence with $j-i$
arbitrarily large and $\norm{P_j-P_i}<\e/H$. Then
$\norm{P_jP_i^{-1}-I}<\e$, and both $P_lP_i^{-1}$ and its
inverse have norm at most $H^2$ for $i\le l\le j$. Thus the
intervening word gives a long interval of controlled norms and
changes the product by a small relative error at its end.

Fix a prefix and $k$. Continue with a fiber-chaotic law. By compactness
we can mark finitely many times after the prefix so that for every
unit vector some marked length is below $1/(4kH^2)$ and some
marked length is above $2kH^2$. After each marked letter we shall
insert a word as in the preceding paragraph.
Let $t_1<\cdots<t_d$ be the original marked times, $t_0=0$, and
let $S_i$ be the product from $t_{i-1}+1$ to $t_i$. If $V_i$ is
the final product of the $i$th inserted word, the product just
before that insertion is
\[
              S_i V_{i-1} S_{i-1}\cdots V_1 S_1 .
\]
These finitely many expressions are continuous at
$(I,\ldots,I)$. Thus we may first choose $\e$ so that all marked
bounds hold with $1/(2kH^2)$ and $kH^2$, respectively, for the
same unit vectors. The choice is uniform in the lengths of the
insertions. During an insertion the relevant lengths are then
below $1/(2k)$ or above $k$, respectively, by the bounds on both the partial
products and their inverses.

Choose the lengths successively. During each insertion, let $N$
be the total number of observations up to its end. Require $N\ge k$,
the sum of the sampled operator norms before the insertion divided
by $N$ to be less than $1/(2k)$, and the previous number of
observations divided by $N$ to be less than $1/k$. This is possible
because $\tau$ is infinite. We get the small mean and the high
frequency tests at the observations, and later insertions preserve
all earlier tests. This proves the first assertion. Adjoining $I$
gives \eqref{compact} and preserves any original fiber-chaotic law.
Conversely, \eqref{four} gives \eqref{fiber}, since the lower
and upper Euclidean means are zero and infinite, respectively.
Deleting the identity letters leaves infinitely many letters and
preserves both limits in \eqref{fiber}.
\end{proof}

\subsection{Exceptional directions}

\begin{lemma}\label{esc}
Suppose that for every $0<\delta\le1$ there exist $C,p>0$ such
that for all $R\ge2$ and every word of length $n$,
\begin{equation}\label{poly}
              N_R(n,w)\ge\delta n\quad\Longrightarrow\quad
                        n\le CR^p .
\end{equation}
For each $\omega\in\Om$, outside a set of projective directions
of Hausdorff dimension zero, we have
\[
   \lim_{N\to\infty}\frac1N
       \#\{1\le j\le N:\norm{P_j(\omega)v}\le r\}=0
                                      \quad\text{for every }r>0 .
\]
Consequently $M_N(v)\to\infty$ and $T_N(v)\to1$ there.
\end{lemma}
\begin{proof}
Fix $\omega$, an integer $r\ge1$ and a rational $0<\delta<1$.
Apply \eqref{poly} with $\delta/2$ and take $\beta>0$ such that
$\beta p<1$. For large $N=2^l$, fewer than $\delta N/2$ indices
$j\le N$ have $\norm{P_j}\le N^\beta$. For any of the remaining
indices, writing a unit vector in the right singular basis shows
that $\norm{P_j u}\le r$ implies that $[u]$ lies within angle
$2rN^{-\beta}$ of the least singular direction.

Consider the directions with at least $\delta N$ visits to the
ball of radius $r$ by their unit representatives. Each uses at
least $\delta N/2$ of the remaining indices. Two directions
separated by more than $4rN^{-\beta}$ use disjoint sets of these
indices. A maximal separated subfamily therefore has at most
$2/\delta$ elements, and the balls of radius $4rN^{-\beta}$ about
them cover all the directions under consideration. For every
$s>0$ the sum of the $s$th powers of the diameters of these covers
over the dyadic scales is bounded by a tail of
\[
                 \frac{2}{\delta}(8r)^s
                   \sum_l 2^{-l\beta s}<\infty .
\]
The limsup set has Hausdorff dimension zero. Passing from an
arbitrary time to the next dyadic time reduces a positive frequency
by at most a factor two. Take the countable union over $r,\delta$
and rescale the vector. Outside this union the lower Euclidean
mean is at least every fixed $r$, and the truncated mean tends to
one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{chaosthm}]
Suppose \eqref{shorten} holds and \eqref{compact} fails.
By \eqref{count}, $N_R(n,w)\ge\delta n$ implies
$\log(2n)\le(C/\delta)\log(2R)$. Hence Lemma~\ref{esc} gives
the second assertion.

Suppose now that the plane is mean scrambled in one of the
two metrics. The zero lower mean, even after truncation, implies
$\liminf_j\norm{P_jv}=0$ for every $v\ne0$. Thus \eqref{shorten}
holds, and Proposition~\ref{large} together with the first test in
\eqref{tests} gives a fiber-chaotic law. If \eqref{compact} failed,
the exceptional set just obtained would have to contain all of
$\PP$, a contradiction. Conversely, the existence of a
fiber-chaotic law and \eqref{compact} imply \eqref{four} for a
residual set of laws by Proposition~\ref{wait}. Each such law
makes the plane mean scrambled in both metrics.
\end{proof}

\subsection{A common law from one-sided shears}\label{passage}

Write $p=(1,0)^{\mathsf t}$ and
$U_t=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$.
We use the slope $x/y$, so $[p]=\infty$. Let
\[
       {G}_\pm=\overline{\Gm\cup(-\Gm)}\cap\GL_2(\R).
\]
This is a semigroup. For any finite list of its elements we can
approximate each of them, up to sign, by a product in $\Gm$. By
continuity, strict inequalities for the lengths at the ends of
these products persist uniformly on the prescribed compact sets.
There is no corresponding assertion for the intermediate letters
of the approximating words.

\begin{lemma}\label{crossing}
Suppose \eqref{contract} fails, $U_1\in{G}_\pm$, and
some $H\in\Gm$ moves $[p]$. Suppose there are matrices
$V_i=\left(\begin{smallmatrix}a_i&b_i\\ c_i&d_i\end{smallmatrix}\right)
\in{G}_\pm$ of positive determinant such that
\[
     0<|c_i|\longrightarrow0,\qquad
     |a_i/c_i|+|d_i/c_i|\le C .
\]
Then there exists a fiber-chaotic law.
\end{lemma}
\begin{proof}
Fix a prefix, extending it first to length at least $k$.
On its image of the unit circle consider the vectors with slopes
in a fixed nondegenerate compact interval $I\subset\R$. Applying
a fixed positive integral power of $U_1$, we can arrange that
$1\le z+d_i/c_i\le C_I$ on the translated interval of slopes $z$.
After $V_i$ the second coordinate is $c_i(z+d_i/c_i)y$, and the
new slope is
\[
         a_i/c_i-\frac{\det V_i}{c_i^2(z+d_i/c_i)} .
\]
Since $\norm{V_i}\ge1$, $|b_i|$ is bounded away from zero for
large $i$. Hence $\det V_i/c_i^2\to+\infty$. The slope interval
$[u_i,v_i]$ tends uniformly to the left and its length tends to
infinity, whereas the second coordinates tend uniformly to zero.
By successive applications of $U_1$ we can therefore make each
vector in this set have length less than $1/k$ at some time.

The stopping time must also allow us to treat the complementary
arc. Let $z_0$ denote the finite slope of $H^{-1}[p]$ and take $n_i$
integral with
$z_0-2\le u_i+n_i\le z_0-1$. For large $i$ the final interval
contains $z_0$ in its interior. A slope which has not yet reached
zero has modulus at most $|z_0|+2$ at the end. Each other slope
has passed within one of zero. These bounds justify the preceding
small-length assertion also with this stopping rule.
Now apply $H$. The complement of the interior of the original
arc has compact image missing $[p]$, since the preimage of $[p]$
was interior to the treated arc. Its slopes are contained in
another compact interval. Repeat the construction there. This
gives all the small observations, with strict margins by taking
$i$ large at each of the two stages. The approximation observation
above gives a finite extension in the original alphabet. We obtain
\eqref{shorten} and hence the upper tests by
Proposition~\ref{large}. The finite word argument gives a fiber-chaotic law.
\end{proof}

\begin{theorem}\label{half}
Suppose \eqref{contract} fails and some product moves $[p]$.
If $U_t\in{G}_\pm$ for every $t\ge0$, the following are
equivalent.
\begin{enumerate}
 \item there is no common invariant interval,
 \item \eqref{shorten} holds,
 \item there exists a fiber-chaotic law.
\end{enumerate}
\end{theorem}
\begin{proof}
An invariant interval gives nonnegative representatives in a
fixed basis, as in Lemma~\ref{cone}. The image of $(1,1)^{\mathsf t}$
under a nonnegative matrix has norm at least its operator norm.
After returning to the original basis this gives a fixed vector
whose images have norms bounded away from zero. Thus (2) implies (1), and
(3) implies (2).

Suppose (1) holds. The closure of the ${G}_\pm$-orbit of
$[p]$ contains a finite point, and with each finite $x$ it contains
$[x,+\infty]$. It is forward invariant and must therefore be the
whole projective line. Choose a product $B$ moving $[p]$ and
$V\in{G}_\pm$ with $V[p]$ finite and
$V[p]<B^{-1}[p]$ in the slope coordinate. There is $t_0>0$ such
that $Y(t)=BU_tV$ fixes $[p]$ at $t_0$. Its lower left entry
has derivative $B_{21}V_{21}\ne0$. If $\det Y(t)<0$, replace
$Y(t)$ by $Y(t_0)Y(t)$. The zero remains simple since $Y(t_0)$
is invertible upper triangular. We now have positive determinant
and diagonal entries of the same sign near $t_0$.
Approach $t_0$ on the side on which the lower left entry $c$
has sign opposite to both diagonal entries $a,d$. Multiplication
on the left by $U_{-a/c}$ and on the right by $U_{-d/c}$ leaves
$c$ unchanged and makes both diagonal entries zero. Both parameters
are positive. Lemma~\ref{crossing} proves (3).
\end{proof}

\begin{proof}[Proof of the interval assertion in Theorem~\ref{observe}\textup{(2)}]
By Theorem~\ref{returns} the absolute determinants are at least
one and we have \eqref{block}. Choose signs and rescale the axes
so that $d>0$ there. The limit $S$ of $B_m$ interchanges the
axes, $SDS=D^{-1}$, and $SJ=U_d$, up to the allowed signs.
In particular, $U_{d e^{-2m\lambda}}=D^{-m}U_dD^m\in {G}_\pm$.
Taking powers with exponents $\lfloor te^{2m\lambda}/d\rfloor$
and then limits gives $U_t$ for every $t\ge0$. Since $J$ moves
$[p]$, Theorem~\ref{half} applies.
Any common interval must be a ray $[a,+\infty]$ with finite $a$.
Indeed, invariance under all $U_t$ implies this representation.
As both $D$ and $D^{-1}$ preserve it, $a=0$. Thus one need only
test whether each original letter preserves the closed first
quadrant projectively. This includes the letters increasing area,
which do not occur in sufficiently close returns to $I$.
\end{proof}

\section{Mean Li--Yorke chaos at prescribed times}\label{sampling}

\begin{proof}[Proof of the sampling assertion in Theorem~\ref{observe}(1)]
Suppose that the plane is mean scrambled along $\tau$ for one of
the two metrics. Then $\liminf_j\norm{P_jv}=0$ for all $v\ne0$
along the same law. Proposition~\ref{large} and the finite word
argument give a fiber-chaotic law. Conversely, assume that such
a law exists and that some law satisfies \eqref{samplecompact}.
It suffices to prove \eqref{four} for a residual set. When
\eqref{compact} holds, this follows from Proposition~\ref{wait}.
Otherwise we have both \eqref{shorten} and infinite returns.
By Theorem~\ref{returns} all absolute determinants are at least
one, and hence Theorem~\ref{schedule} applies.
Use the groups in \eqref{groups} and the construction following
\eqref{tailerror}. Write $H\ge1$ for a common bound on the norms
and inverse norms of the inserted products at the observations in
the interior groups, in the original basis. Fix any initial
prefix. Continue according to a law satisfying \eqref{samplecompact}, using its
letters at their original indices after the prefix. This changes
all later products by the same invertible right factor. Along a
subsequence of group starts $r_i$ the products therefore converge
to an invertible matrix $Q$.

Starting from $Q$, choose a finite portion of a fiber-chaotic law with
finitely many marked times so that every unit vector has at some
marks lengths below $1/(4kH)$ and above $2kH$, respectively.
This is possible by compactness. Starting instead at a sufficiently
late $r_i$ of the chosen subsequence, follow the finite word and
insert after each mark an even number of the blocks used in
\eqref{tailerror}. After each insertion resume the word at the
adjusted endpoint of that insertion. The number of letters up
to the next mark is fixed. Thus we may start so late that the
error in \eqref{tailerror} is as small as desired simultaneously
for all insertions, independently of their lengths. Continuity of
the finitely many marked products, ignoring overall signs, gives
the same bounds with $1/(2kH)$ and $kH$.

During the interior groups of a corresponding insertion, the
sampled lengths are therefore below $1/(2k)$ or above $k$.
For a lower test, stop at the last observation of the last
interior group, before the ending group. Make the number of
observations so large that the sum of all earlier sampled operator
norms up through the starting group, divided by that number, is
below $1/(2k)$. For an upper test require instead that the
fraction of these earlier indices be less than $1/k$. We may
require at least $k$ observations in both cases. The exceptional
starting group has at most $l$ observations, with products fixed
once the word up to that group is fixed. We can also bound them
by multiplying the norm at the adjusted start by a fixed power
of the largest letter or inverse norm, regardless of the next
gap. No ending group enters the estimate at its own stage.
The resulting tests remain true under all further extensions.
The open set argument for \eqref{tests} applies verbatim to the
fixed observation times, proving \eqref{four} on a residual set.
\end{proof}

\begin{proof}[The growth assertion in Theorem~\ref{observe}\textup{(2)}]
We first choose a nondecreasing $g\ge2$ with $g(j)=o(f(j))$ for
which the series in Theorem~\ref{peak} still converges. To see
this, choose levels $x_k\uparrow\infty$, $k\ge1$, with
$x_1\ge4$, $x_{k+1}\ge4x_k$ and
\[
    \sum_{f(j)\ge x_k}\frac1{f(j)^2\log f(j)}\le 2^{-4k}.
\]
On $[x_k,x_{k+1}]$ interpolate the values $x_k/2^k$ and
$x_{k+1}/2^{k+1}$ linearly. Increase the levels if necessary so
that $x_k\ge 4^{k+1}$. The resulting function lies between
$x/2^{k+1}$ and $x/2^k$ on that interval. Composing with $f$,
and using $2$ below $x_1$, gives the assertion by summation over
$k$, since $f(j)\to\infty$.

By Theorem~\ref{peak} take a sequence with partial products $Q_j$
of norm at most $C g(j)$ and a subsequence converging to an
invertible $Q$. We use successive initial segments of this same
sequence. At a stage starting with a product $P$ at time $s$,
require that
\[
                C\norm P\,g(j)\le f(s+j)\qquad(j\ge1).
\]
For $\norm P$ bounded by any specified constant this holds for
all sufficiently large $s$, first for large $j$ by $g=o(f)$ and
then for the remaining finite set. We may enlarge $f$ by one
constant factor for the initial stage, which does not affect the
asserted order bound.

Starting at $QP$, take a finite word witnessing the two strict
instantaneous tests at level $k$ for every unit vector, using a fiber-chaotic law.
Its length and all intermediate norms are bounded in a
neighborhood of $QP$, and the tests persist there by compactness.
First follow $Q_j$ from $P$ to a sufficiently late index of the
convergent subsequence. Then apply the chosen finite word. The
index can be chosen so late that $f$ bounds every norm in this
word and the displayed requirement holds at the next stage, since
the terminal norm has a fixed bound. Repeating with $k\to\infty$
gives one law with \eqref{fiber} and the required growth.
\end{proof}

\subsection{The case of short gaps}

\begin{proof}[Proof of Theorem~\ref{observe}(3) for $b\le0$]
Assume more generally that $a\log i\le g_i$ and
$\gamma g_i\le\log i+C$ for all large $i$, with $a>0$.
Theorem~\ref{returns} allows us to apply Lemma~\ref{rows} to
any fixed law. We prove that
\[
   \dim_{\rm H}\{v\in\T:\liminf_N T_N^\tau(v)=0\}=0,
\]
with the convention that the empty set has dimension zero.

Fix an integer $L\ge 3$ and let $\delta=1/(8(L+1))$. For $N=2^j$
let $R_j$ be the $\lceil(1-\delta)N\rceil$-th smallest of
$\norm{P_{t_i}}$, $N\le i<2N$, counted with multiplicity.
We claim that for $R\ge2$,
\begin{equation}\label{quantile}
   \#\{j:R_j\le R\}\le C_L R^{2/L}\log^2(2R).
\end{equation}
Write $Z_i=z_{t_i}$ and $u_i^*=u_{t_i}$ in the notation of
Lemma~\ref{rows}. Call an index $i$ good if $\norm{P_{t_i}}\le R$.
Then $|Z_i|+|u_i^*|\le\log R+C_0$ by \eqref{rowid}. An estimate
using the absolute values of the two endpoint terms in each gap
would give a loss of order $R^2$ in place of $R^{2/L}$. We keep
their difference until we have summed over $L$ gaps.
Take $N\ge(2R)^M$ with $M$ a sufficiently large fixed constant.
Suppose $i,i+1$ are good in this block and no letter increases
area in $(t_i,t_{i+1}]$. There is a nondiagonal step, since
otherwise $Z_{i+1}-Z_i\ge\alpha g_i>2(\log R+C_0)$.
Let $r$ and $s$ be the numbers of diagonal steps preceding the
first and following the last nondiagonal step, respectively.
Put $v_i=u_{i+1}^*-u_i^*$. We show that
\begin{equation}\label{signedgap}
                 v_i\ge cN^{-1}\exp(Z_{i+1}-Z_i).
\end{equation}

It suffices to consider $v_i<1$, since $e^{Z_{i+1}-Z_i}\le C R^2$.
At the input of the first nondiagonal step,
\[
   |z|\le\max\{\log R+C_0,Z_i+\gamma r\}.
\]
At the output of the last one the bound is
$\max\{\log R+C_0,-Z_{i+1}+\gamma s\}$. Across this last step
$|z|$ changes by at most a fixed constant by \eqref{rowid},
since $u$ increases by at most one and the alphabet is finite.
Applying \eqref{rowgain} at the two inputs gives
\[
 v_i\ge c\min\{R^{-2},
        \max(e^{-2Z_i-2\gamma r},e^{2Z_{i+1}-2\gamma s})\}
 \ge c\min\{R^{-2},e^{Z_{i+1}-Z_i-\gamma g_i}\}.
\]
For the last inequality use $\max(x,y)\ge\sqrt{xy}$ and
$r+s\le g_i$. Only the larger of the two estimates is used, so
the first and last nondiagonal steps may coincide. As
$e^{-\gamma g_i}\ge c'/N$ and $e^{Z_{i+1}-Z_i}\le CR^2$,
the assumption $N\ge R^4$ gives \eqref{signedgap}.

Now suppose that $i,\ldots,i+L$ are good and that the absolute
determinant is constant throughout these gaps. The only endpoint
terms left in the product of the lower bounds in \eqref{signedgap}
are the first and the last, since
\[
 \prod_{\nu=i}^{i+L-1} e^{Z_{\nu+1}-Z_\nu}
       =e^{Z_{i+L}-Z_i}\ge cR^{-2}.
\]
Applying the arithmetic-geometric mean inequality to
$v_i,\ldots,v_{i+L-1}$, we obtain
\[
 u_{i+L}^*-u_i^*\ge \frac{cL}{N}
          \exp\left(\frac{Z_{i+L}-Z_i}{L}\right)
          \ge \frac{c'L}{N} R^{-2/L}.
\]
For $R_j\le R$ partition the block into disjoint groups of
$L+1$ consecutive indices and a remainder. At most $\delta N$
groups contain a bad index. Up to the last good index in the block,
only $O(\log(2R))$ letters can have increased area, since
$\Delta_{t_i}\le R^2$ there. Thus at least $c_LN$ groups remain
for large $N$, and their total increase in $u$ is at least
$c_L'R^{-2/L}$.

Consider any finite collection of these dyadic blocks. The number
of letters increasing area up to the last good observation of the
\emph{whole collection} is still $O(\log(2R))$. Between consecutive
such letters $u$ is nondecreasing. Since the intervals counted are
disjoint and both endpoint values of $u$ have modulus at most
$\log R+C_0$, the sum of the increases is at most $C\log^2(2R)$.
Dividing by the preceding lower bound per block and including the
$O_L(\log(2R))$ blocks with $2^j<(2R)^M$ gives \eqref{quantile}.

In particular $\sum_j R_j^{-s}<\infty$ for every $s>2/L$, by
grouping the $R_j$ between successive powers of two. If
$\liminf_n T_n^\tau(v)=0$, infinitely many blocks have fewer
than $\delta N/2$ indices with $\norm{P_{t_i}v}>1/2$. Indeed,
when $T_n^\tau(v)<\delta/16$, take the largest dyadic $N$ with
$2N\le n$. There are at most $2nT_n^\tau(v)<\delta N/2$ failures
since $N>n/4$. At least $\delta N/2$ indices in
the block then have both $\norm{P_{t_i}}\ge R_j$ and
$\norm{P_{t_i}v}\le1/2$. Each index restricts the projective
direction to an arc of diameter $O(R_j^{-1})$ by singular value
decomposition. Directions separated by more than this diameter
use disjoint sets of indices. As in Lemma~\ref{esc}, a maximal
separated family therefore gives a cover by $O_L(1)$ arcs of
length $O(R_j^{-1})$, also on the circle. The limsup has
Hausdorff dimension at most $2/L$. Letting $L$ tend to infinity
proves the assertion and excludes both mean properties.
\end{proof}

\subsection{One use of a matrix increasing area}\label{oneuse}

For a finite word $w$ denote by its cost the number of occurrences
of letters outside $\A_0$. Given $\tau$, let $b_\tau$ be the least
integer $r\ge0$ with the following property. For each integer $k\ge2$
there exists a word $w$ of cost at most $r$ such that for every
$v\in\T$ there exist $N,L\ge k$ with $t_N,t_L\le |w|$ and
\begin{equation}\label{finitetest}
 M_N^\tau(v)<1/k,\qquad
 L^{-1}\#\{i\le L:\norm{P_{t_i}v}>k\}>1-1/k .
\end{equation}
If no such $r$ exists, put $b_\tau=\infty$. The word is common
to all directions at the given accuracy. Words for different $k$
need not be prefixes of one law.

\begin{theorem}\label{once}
Suppose that $|\det A|\ge1$ for every $A\in\A$ and that every
law has unbounded partial products, but some law has bounded
products at all $t_i\in\tau$. In the coordinates of
\eqref{block} with $d>0$ let $I_+=[0,+\infty]$ in the slope
coordinate. Then
\[
 b_\tau=
 \begin{cases}
 1,&\text{if }B I_+\not\subset I_+\text{ for some }B\in\A,\\
 \infty,&\text{otherwise}.
 \end{cases}
\]
In the first case any one such letter can be specified in advance
as the only letter of positive cost. After any prescribed prefix,
a further cost of one suffices. In particular $b_\tau=1$ if and
only if a residual set of laws satisfies \eqref{four}.
\end{theorem}
\begin{proof}
Theorems~\ref{schedule} and~\ref{returns} give the pair and
the common interval for $\A_0$. Products of cost zero cannot
shorten a fixed interior vector arbitrarily, by the argument in
Theorem~\ref{half}. This also rules out any finite cost if all
letters preserve the quadrant.

Fix a letter $B$ which does not preserve the interval. In the
coordinates of \eqref{block} a fixed factor in the thresholds
accounts for the change of basis.
The closure up to sign of the products of $D,J$ contains $U_t$
and $S U_t S$ for every $t\ge0$, by the proof of
Theorem~\ref{observe}\textup{(2)}. Choose
$V=S U_t S$ with $t>0$ so that $BVp$ has two nonzero coordinates
of opposite signs. This is possible by openness, since $Vp=(1,t)^{\mathsf t}$.

Consider first the instantaneous inequalities on a compact set
of vectors disjoint from zero. Choose $\delta>0$ so that
$\max(|x|,|y|)\ge\delta$ on this set. A sufficiently high power
of $D$ makes the lengths as large as required for $|x|\ge\delta$.
On the remaining set the second coordinate after this fixed power
is still bounded away from zero. A single $U_a$ with large $a>0$
therefore suffices for these vectors.
Call the vectors at this stage $v$. For $\epsilon>0$, apply $D^m$.
Its second coordinate on these vectors tends uniformly to zero.
All $v$ with $\norm{D^m v}<\epsilon$ have been treated for the
small test. For large $m$ the others have $[D^m v]$ uniformly
close to $[p]$. Thus after $V$ followed by $B$ their slopes
lie in a compact subinterval of $(-\infty,0)$. Now apply $D^s$,
with $s$ large enough that their second coordinates have modulus
less than $\epsilon/2$. Their slopes remain negative and, for
these fixed $m,s$, bounded. If the slope is $z<0$, applying $U_1$
exactly $\lceil-z\rceil$ times gives a slope in $[0,1)$ and hence
a length less than $\epsilon$. The maximum of these integers is
finite, so one word gives all the required times. Replacing the finitely many neutral
factors by actual neutral words preserves the tests with a small
relaxation of the thresholds. There is only one use of $B$.

For \eqref{finitetest}, start the construction of
Section~\ref{prescribed} after the given prefix, omitting finitely
many groups if necessary. It uses only $D,J$. Along a subsequence
of adjusted group starts the products converge in $\GL_2(\R)$.
Apply the preceding instantaneous construction to the image of
the circle by this limit. The insertion argument of
Section~\ref{sampling}, starting at these adjusted times, applies
to this fixed finite list of marks with arbitrarily strict margins.
All inserted words have cost zero. This proves the upper bound
and gives \eqref{four} on a residual set by the cylinder argument.
\end{proof}

In contrast, every law satisfying \eqref{four} has infinitely many
letters of positive cost. Otherwise take the inverse image, under
the product up to the last such letter, of an interior vector of
the quadrant. Its subsequent images have lengths bounded away
from zero, which contradicts the lower mean condition.

\subsection{Positive logarithmic correction}\label{preparation}

\begin{proof}[Proof of Theorem~\ref{observe}(3) for $b>0$]
Suppose that for some $b>0$ and all sufficiently large $i$,
\[
                  \gamma g_i\ge\log i+b\log\log i-C .
\]
As in part (1), either mean property implies the existence of a
fiber-chaotic law. Conversely, suppose there is such a law.
By part (2) some letter $B$ takes a point of $I_+$ outside it. Take
$\lambda=\gamma$ and $d>0$ in \eqref{block}. Put
\[
 \sigma=\min(b,1/2),\qquad m=\lceil1/\sigma\rceil,\qquad
 w_i=e^{-\gamma g_i}\le \frac{C'}{i(\log i)^\sigma}.
\]
We prove that a residual set of laws satisfies \eqref{four} and
that $1\le b_\tau\le m$, with the same upper bound for the
additional cost after any prescribed prefix. For $b>1$ we already
have $b_\tau=1$ by Theorems~\ref{schedule} and~\ref{once}.

For fixed $A>1$ we have $\sum_{i=n}^{\lfloor An\rfloor} w_i
=O((\log n)^{-\sigma})$. Thus the products used in the proof of
Theorem~\ref{schedule} can be kept bounded over such an interval
even when $\sum_i w_i$ diverges. This only controls products
\emph{relative} to time $t_n$. Moreover, a bound on $P_{t_n}$
alone does not control the sum of the first $n$ terms of the mean.
We give the details of the two estimates separately.

\emph{Step 1.} Use the norm in the coordinates of \eqref{block}.
Let $Q$ be any
product of $D,J$ and $H=\norm Q\ge1$. There is a word $W$ with
one occurrence of $B$ and all other letters in $\{D,J\}$ such that
\begin{equation}\label{reduction}
 \norm{WQ}+\norm{(WQ)^{-1}}\le C,\quad
 |W|\le C\log^2(2H),\qquad
 \max_{V\ {\rm prefix\ of}\ W}\norm{VQ}\le (2H)^C .
\end{equation}
Here we identify a word with its product except in the notation
for length and prefixes.
A left singular unit vector $v$ for $H$ can be chosen in the
closed first quadrant, since $QQ^{\mathsf t}$ has nonnegative
entries. The two families $U_t,SU_tS$, $t\ge0$, can take any ray
in this quadrant to a given interior ray. In the coordinate $x/y$
one increases a finite slope by translation, or decreases a
positive slope by adding to its reciprocal. Choose the target
ray to be one on which $B$ gives coordinates of opposite signs.
Approximation by actual words in $D,J$ and compactness give
a finite list of words $V$ such that for each $v$ some
$BVv=(x,y)^{\mathsf t}$ has $xy<0$ and $|x|,|y|$ bounded above
and away from zero. Thus $t=-x/y$ is positive and bounded, and
$U_t BVv$ has first coordinate zero.

In approximating $U_t$ we also have to control the partial products
of the approximating word. From \eqref{block}, up to sign,
\[
                    SB_j=U_{d e^{-2\gamma j}} .
\]
By successively taking integer parts of the remainder divided by
$d e^{-2\gamma j}$, beginning at $j=0$, we obtain a sum of these
parameters within $H^{-2}/2$ of $t$. Indeed at stage $j$ the
remainder is less than $d e^{-2\gamma j}$, and after the first
stage the digits are at most $\lceil e^{2\gamma}\rceil$. We use
$O(\log(2H))$ factors, each with $j=O(\log(2H))$. Replace each
$S$ by $B_l$ for the same $l=\lceil C_1\log(2H)\rceil$. Up to sign,
each new factor differs from the corresponding shear by at most
$C e^{-2\gamma l}$. Products of the new factors over any consecutive
range have norm at most
\[
                  \exp(t+C\log(2H)e^{-2\gamma l}),
\]
by multiplying the individual norm bounds. Telescoping the
errors, we obtain an actual product $A$ within $H^{-2}$ of $U_t$
up to sign, on taking $C_1$ sufficiently large. An unfinished
factor has at most $O(\log(2H))$ letters and norm at most a fixed
power of $2H$.

Choose $r$ with $H\le e^{\gamma r}<e^\gamma H$ and put $W=D^rABV$.
The first coordinate of $ABVv$ is $O(H^{-2})$ and the second is
bounded. Hence $\norm{Wv}=O(H^{-1})$, while $\norm W=O(H)$.
The two singular values of $Q$ are $H$ and $H^{-1}$. Decomposing
its image in the corresponding left singular directions gives
\[
              \norm{WQ}\le H\norm{Wv}+H^{-1}\norm W\le C .
\]
Since $|\det(WQ)|=|\det B|$, the inverse is bounded as well.
The number and lengths of the factors and the estimate for an
unfinished factor give the other bounds in \eqref{reduction}.

\emph{Step 2.} Return to the original norm. Between $t_h$ and $t_k$, for
$k>h$ sufficiently late, the blocks of Section~\ref{prescribed}
give a word in $D,J$ whose partial products relative to $t_h$,
and their inverses, at all the observations up to $t_k$ are
bounded by
\begin{equation}\label{finitewindow}
                     C\exp\left(C\sum_{h\le i<k}w_i\right).
\end{equation}
Indeed start at $t_h$ and adjust each subsequent time by zero
or one to alternate parities. If the last adjusted time is
$t_k+1$, omit the last letter. Moving back one step costs a
bounded factor. The estimate follows as in \eqref{tailerror},
using the finite sum. Also, a word of any prescribed length
with uniformly bounded final product and inverse is available
by taking a single block of odd length and, if necessary, one
extra $D$, with the empty word allowed.

Extend an arbitrary prefix by $D$ to a fixed sufficiently late
$t_h$. For arbitrarily large $k$ we construct extensions such that
\begin{equation}\label{prepared}
 \norm{P_{t_k}}+\norm{P_{t_k}^{-1}}+
           \frac1k\sum_{i=1}^k\norm{P_{t_i}}\le C_* ,
\end{equation}
where $C_*$ may depend on the prefix. Put $x=\log n$ and
$q_j=\max(1-j\sigma,0)$. By integration, \eqref{finitewindow}
between $h$ and $n$ gives the bound $\exp(O(x^{q_1}))$.
Write $P_{t_n}=QP_{t_h}$. Only $Q$ is known to be a product
of $D,J$. We apply Step 1 to $Q$, so that after the correction
the product is $(WQ)P_{t_h}$ and the fixed right factor is unchanged.
Fill the time up to the first observation at or after completion
with a word of bounded final norm and inverse as above. The
intermediate letters of this last word are not observed.
The new index is $n_1=n+O(1+x^2)$. During the correction the
sum of sampled norms is at most
$O(1+x^2)\exp(O(x^{q_1}))=o(n)$, by \eqref{reduction}. At $n_1$
the product and inverse are uniformly bounded, and the average
of sampled norms is bounded by $\exp(C_1' x^{q_1})$ for a fixed
$C_1'$.

The bound for the average still depends on $n$. Suppose that at
$n_{j-1}$, where $\log n_{j-1}\sim x$, the product and its inverse
are bounded and the average is at most $\exp(C_{j-1}'x^{q_{j-1}})$.
For $2\le j\le m$ choose the length of the next interval so that
the sum already accumulated is at most the new observation index.
More precisely, use \eqref{finitewindow} from $n_{j-1}$ to
\[
       k=\left\lceil n_{j-1}
           \exp\big((C_{j-1}'+1)x^{q_{j-1}}\big)\right\rceil .
\]
The earlier sum divided by $k$ is at most one, $\log k\sim x$,
and
\[
 \sum_{n_{j-1}\le i<k} w_i
       \le C x^{-\sigma}(1+\log(k/n_{j-1}))
       =O(1+x^{q_j}).
\]
For $j<m$ apply Step 1 to $P_{t_k}P_{t_{n_{j-1}}}^{-1}$, the
product just formed, and fill to the next observation. The
contribution during this correction is at most
$O(1+x^2)\exp(O(1+x^{q_j}))=o(k)$, since $q_j<1$.
This gives the induction bounds at $n_j=k+O(1+x^2)$. At each
stage the exponent decreases by $\sigma$ until $q_m=0$. Hence
$m-1$ corrections suffice. There are only finitely many bounded
right factors, independently of $n$, and the last interval gives
\eqref{prepared} without a correction.

\emph{Step 3.} By \eqref{prepared} the terminal products converge
along a subsequence to a matrix in $\GL_2(\R)$. On the image of
the circle under this limit use the instantaneous construction
in Theorem~\ref{once}. It uses only $D,J,B$ and requires no
boundedness hypothesis along $\tau$. This gives a fixed word
with one occurrence of $B$ and finitely many marked times.
Start a piece of the word at an adjusted time
$s_i\in\{t_i,t_i+1\}$, initially $s_k=t_k$. If the piece has
length $r$ up to its next mark, start the blocks there at
$s_i+r$. Choose the subsequent offsets anew so the block lengths
are odd. Stop at $s_l$ with $l-i$ even and $l=Ai+O(1)$, where
$A>1$ is fixed. The gap lengths tend to infinity. Up to sign the
product of the insertion differs from $I$ by at most
\[
          \exp\left(C e^{\gamma r}\sum_{i\le j<l} w_j\right)-1
                          =o(1).
\]
At $t_{i+1},\ldots,t_{l-1}$ the relative norms and inverse norms
of the insertion are bounded by a constant $H_0$ independent of
the fixed ratio $A$ and of $r$, once the starting index is large
enough. This follows by comparison with powers of $S$ and by
moving back at most one letter.

For accuracy $p_0\ge2$ choose the instantaneous thresholds
$1/(4p_0H_0)$ and $2p_0H_0$. The finitely many marked products
converge up to sign to the prescribed ones, for any fixed choices
of the ratios. Hence the corresponding interior observations
give lengths below $1/(2p_0)$ or above $p_0$, respectively.
At the start of the first piece the preceding sampled norm sum
is at most $C_* i$. At each subsequent start it is still at most
a constant times $i$, since the marked products are bounded and
the observation at an adjusted endpoint differs by at most one
letter. These constants can be chosen independently of the fixed
ratios by using the preceding bounds with error less than one.
Choose the ratios large enough that the earlier sum divided by
$l-1$ is below $1/(2p_0)$ and $i/(l-1)<1/p_0$ at each stage.
Then take the initial $k$ sufficiently large. Stopping the averages
at $l-1$ proves \eqref{finitetest} with accuracy $p_0$.

The word has additional cost $m$. Cost zero is excluded by the
invariant quadrant of $\A_0$. Each direction has both required
observations in the same word, although the marks may differ.
Since the initial prefix was arbitrary, the open dense set argument
for \eqref{tests}, with indices taken along $\tau$, gives
\eqref{four} for a residual set of laws.
\end{proof}

\section{The number of occurrences of an additional matrix}\label{costsec}

In Theorem~\ref{once} one occurrence sufficed because of the
particular products available at zero cost. Suppose now that the
products of a finite family of matrices contain $U_w,U_{-w}$
for some $w>0$, as well as a matrix $H$ moving $[p]$. Assign
cost zero to the letters of this family and call them neutral.
In this section neutrality entails no determinant condition.
Adjoin a letter $B\in\GL_2(\R)$ of cost one, distinguished by its
label even if its matrix is already present. Let $\mathcal W_j$
denote the set of products with exactly $j$ occurrences of $B$.
For $V\in\Gm$ put $c(V)=V_{21}$. Then $wc(V)=\tr((U_w-I)V)$.
With these costs define $b_\tau$ by \eqref{finitetest} as before.
The minimum and infimum of the empty set are taken to be $+\infty$.

\begin{theorem}\label{budget}
For every $\tau$,
\begin{align*}
 b_\tau
 &=\min\{j\ge0:\inf_{V\in\mathcal W_j}\norm{Vp}=0\}\\
 &=\min\{j\ge0:\inf_{V\in\mathcal W_j,\ c(V)\ne0}|c(V)|=0\}.
\end{align*}
For each fixed $\tau$, the existence of a fiber-chaotic law,
the two mean scrambled properties on the plane along $\tau$ and
the validity of \eqref{four} for a residual set of laws are each
equivalent to
\[
                0<|wc(V)|<1\quad\text{for some } V\in\Gm .
\]
This equivalence holds also when $b_\tau=\infty$. The value
of $b_\tau$ bounds the number of occurrences in finite tests of
arbitrary accuracy, with no restriction on the total number in
an infinite law.
\end{theorem}

\begin{proof}
Suppose that the cost in \eqref{finitetest} can be bounded by
$r$ for every $k$. Taking $v=p$, we find a prefix sending $p$
to a vector of length less than $1/k$. Along a subsequence its
cost is constant, say $j\le r$. For a product $V$ in this sequence
with $c(V)=0$, replace $V$ by $HV$. This preserves $j$, makes the
second coordinate nonzero and increases the norm by at most a fixed
factor. Conversely, if $Vp=(a,c)^{\mathsf t}$ with $c\ne0$, take
an integer $n$ nearest to $-a/(wc)$. Then
$\norm{U_w^nVp}\le |c|\sqrt{1+w^2/4}$. Both signs of $n$ are
available at zero cost. Hence the two minima agree and are at most
$b_\tau$.

The product $U_wU_{-w}$ gives a nonempty neutral word equal to $I$. Fix such a word,
and let $L_0\ge1$ bound the norms of its prefixes and their
inverses. At a specified product we can repeat this word until
the new observations outweigh any given finite initial sum or
number of observations. Throughout, lengths change by factors in
$[1/L_0,L_0]$, and the final product is restored exactly. Thus it
suffices to attain lengths $<1/(2kL_0)$ and $>2kL_0$ at finitely
many stages covering the unit circle. The repetitions may be
chosen successively, since $\tau$ is infinite.
For the upper estimates the second coordinates of $v$ and $Hv$
cannot vanish together. By compactness the larger of their absolute
values has a positive minimum on $\T$. Apply a sufficiently large
power of $U_w$ and repeat the identity word at its end. Undo this
power by using $U_{-w}$ and apply $H$, followed by a second power
of $U_w$ and repetitions of the identity word. The total cost is
zero. Denote the product so obtained by $P$.

Suppose the second minimum is attained at $j$. For a product
$V\in\mathcal W_j$ with $c=c(V)\ne0$ use right translation to put
its bottom row in the form $(c,cr)$, $|r|\le w/2$. We keep the
notation $V$ for this translated matrix. The only direction
missed by translations after $VU_w^n P$ is the preimage of $[p]$.
On it $Pv$ has slope $-nw-r$, and hence for a unit representative
\[
    \norm{U_w^n Pv}
       \le \frac{\sqrt{1+w^2/4}\,\norm P}{nw-w/2}.
\]
Choose $n$ first to make this less than $1/(2kL_0)$, and wait
at $U_w^nP$. This choice works for every allowed $r$.
Choose $|c|$ so small that
\[
 \sqrt{1+w^2/4}\,\norm{(c,cr)U_w^nP}<1/(2kL_0).
\]
On the compact set not already covered by the first strict
small-length inequality, the second coordinate after $VU_w^nP$
is nonzero. Rounding by $U_w^a$, $a\in\mathbb Z$, gives length
less than $1/(2kL_0)$ there, using finitely many $a$ by
compactness. Apply these powers successively, waiting and
undoing each power. Only $V$ has used the extra letter. This
proves the exact cost assertion.

For the last equivalence, either mean condition or the existence of a fiber-chaotic law implies
$\inf_{V\in\Gm}\norm{Vp}=0$ and hence the strict test, by using
$H$ as above. With $s(V)=wc(V)$ we have
\[
              s(VU_w^aV)=s(V)\tr V+a\,s(V)^2 .
\]
Taking an integer $a$ with $0<|\tr V/s(V)+a|\le1$, and iterating,
gives arbitrarily small nonzero coefficients. The construction
just given works after any prefix, with no bound on cost now.
For the large values use the two independent rows evaluated after
that prefix. The open dense set argument gives \eqref{four} on
a residual set. Each of these laws gives both mean properties
and is fiber-chaotic by the lower and upper Euclidean means.
\end{proof}

There is a useful connection with Lemma~\ref{crossing}. Given
arbitrarily small nonzero coefficients one can first obtain
positive determinant by the displayed squaring operation and
then round both $a_i/c_i$ and $d_i/c_i$ by the two translations
(in units of $w$). This gives the lemma after a change of
coordinates when \eqref{contract} fails. For the exact cost it
is essential to avoid squaring. The preliminary observation at
$U_w^nP$ allows us to use $V$ just once.

\subsection{The scale of an extra letter}
Suppose now the neutral letters are determinant-one lifts of a
finite symmetric generating set of a discrete nonelementary projective group $\mathcal L$ with cusp $[p]$. By taking a power
of a parabolic and its inverse we obtain the required translations.
Signs are immaterial. For $C\in\GL_2^+(\R)$ put $d=\sqrt{\det C}$,
$A=C/d$, and use $B=\lambda C$, $\lambda>0$.
Write $S_j$ for the products with $j$ uses of $A$ instead of $B$
and let
\[
   a_j=\inf_{V\in S_j,\ c(V)\ne0} w|c(V)|,\qquad
   \beta=\inf_{j\ge1}a_j^{1/j}.
\]
Each infimum is over a nonempty set since a neutral letter or
word can move $[p]$. The norms of the neutral images of $p$ are
bounded away from zero. Otherwise the following identity would give
a sequence of nonidentity conjugates of $U_w$ tending to $I$, contrary
to discreteness,
\[
          V U_w V^{-1}=I+w(Vp)\det(Vp,\cdot)\qquad(\det V=1).
\]
Thus the strict test cannot hold with zero cost. At cost $j$ the
scalar factor is $(\lambda d)^j$. By Theorem~\ref{budget}, for
every fixed $\tau$ the feasible scales are exactly
\begin{equation}\label{cutoff}
      0<\lambda<1/(d\beta),\qquad 1/0=\infty .
\end{equation}
One residual set of laws works for all these scales. Intersect
over the rational scales in the interval, using a larger rational
scale for both lower limits and a smaller one for both upper
limits. Each prefix norm on a fixed vector is nondecreasing in
$\lambda$. The same argument works for any countable collection
of schedules. Neither a zero value of $c$ nor an unattained
infimum at a finite endpoint yields the strict test.

For the next assertion suppose also that $\mathcal L$ is geometrically
finite, i.e., admits a finite-sided fundamental polygon. Let $\Lambda$
denote its limit set, the boundary accumulation set of an orbit in
the hyperbolic plane. A point is conical if the ray from $i$ to it
in the upper half-plane comes within bounded distance of orbit points
at arbitrarily late times. For a Fuchsian group, the points of
approximation of Beardon and Maskit are the conical points. Thus
every point of $\Lambda$ is either conical or parabolic
\citep[Theorems~1 and~2]{beardon}.

\begin{corollary}\label{conical}
For a unit vector $u$ let $C_t=I+t u\det(u,\cdot)$.
The direction $[u]$ is conical if and only if for every $t\ne0$
the extra letter $\lambda C_t$ gives $b_\tau=1$ for every
$\lambda>0$ and every infinite $\tau$. If $[u]$ is parabolic,
then at every integral multiple of its period the cost is infinite
and the feasible scales are exactly $(0,1)$. The same obstruction
holds for all sufficiently large $|t|$ if $[u]\notin\Lambda$.
These assertions hold simultaneously in every finite-index subgroup,
using the same strengths and any symmetric generating alphabet.
\end{corollary}

\begin{proof}
Let $[u]$ be conical and take a rotation $k$ taking $p$ to $u$.
There exist determinant-one lifts $g_j=k\diag(e^{s_j/2},e^{-s_j/2})b_j$
with $s_j\to\infty$ and $b_j$ in a compact set. Indeed, $b_j i$
stays in a bounded hyperbolic ball and the stabilizer of $i$ is
compact. Thus $g_j^{-1}u\to0$ and
\[
         c(g_j^{-1} C_t g_j)=-t\det(p,g_j^{-1}u)^2 .
\]
For $t\ne0$ these entries are nonzero. Otherwise $[u]$ would
belong to the orbit of $[p]$, contradicting the positive lower
bound for the norms of its representatives in the orbit of $p$.
Theorem~\ref{budget} gives $b_\tau=1$.
This works in every finite cover, since replacing orbit points
using finitely many right coset representatives changes distances
by a bounded amount.

If $\langle\mathcal L,C_t\rangle$ is projectively discrete,
the same argument gives $\inf_V\norm{Vp}>0$ over all normalized
products. The scale factor is constant at any fixed cost, so
$b_\tau=\infty$. For $\lambda\ge1$ the lower bound persists under
rescaling. For $0<\lambda<1$ the powers $\lambda^n C_{nt}$ tend
to zero. Thus the feasible interval is $(0,1)$ by
Theorem~\ref{budget}. This applies in particular at a parabolic
point when $C_t$ already belongs projectively to $\mathcal L$,
and passes to every subgroup.

Finally rotate an ordinary point to infinity. Its stabilizer
is trivial, since any real fixed point of a nonidentity group
element is a limit point. For some $R>0$ the neighborhood
$B_R=\{\infty\}\cup\{|x|\ge R\}$ misses every nontrivial
translate of itself. Indeed, otherwise shrinking neighborhoods
would give distinct maps carrying points tending to infinity
to points tending to infinity. A subsequence of the maps,
normalized to norm one, tends to a rank-one matrix by discreteness.
Its image and kernel are limit points, as is seen by applying
the maps and their inverses to $i$. Neither can be infinity,
a contradiction.
In these coordinates $C_t=U_t$. If $|t|>2R$, test a reduced
alternating word on $x_0=|t|/2$. Each nonidentity group factor
takes $B_R$ into $(-R,R)$ and each nonzero translation power
takes the latter back into $B_R$. The initial point stays in
$B_R$ under any translation power. If a group factor occurs,
the final point is within $R$ of an integral multiple of $t$,
hence at least $|t|/2-R$ from $x_0$. A nontrivial pure translation
also moves $x_0$ by at least this distance. This proves discreteness
and completes the proof.
\end{proof}

\subsection{A prescribed number of occurrences at fixed eigenvalues}\label{separation}

Suppose $\mathcal L$ is geometrically finite, nonelementary and
of the second kind, so that $\Lambda$ is a proper perfect subset
of the projective circle. Assume that one complementary interval
has stabilizer generated by a hyperbolic element $h$. As above fix
a marked cusp at $[p]$ and $T=U_w$ in the neutral group. Write
$\lambda_c$ for the right endpoint in \eqref{cutoff}. In this
subsection $c_V$ denotes $c(V)$.

\begin{theorem}\label{least}
Given $0<\rho<1$ and an integer $m\ge2$, there exist an explicit
real analytic curve $C_\theta$ of matrices with eigenvalues $1,\rho$
and an interior parameter $\theta_0$ such that
$\lambda_c(C_{\theta_0})=1/\sqrt\rho$. Every neighborhood of
$\theta_0$ on the curve contains a set of Hausdorff dimension
$\delta=\dim_{\rm H}\Lambda$ on which
\[
   w|c_W|\ge1\quad(W\in S_r,\ 1\le r<m),\qquad
   \inf_{W\in S_m,\ c_W\ne0}|c_W|=0 .
\]
Here $S_r$ uses $C_\theta/\sqrt\rho$. The first inequality also excludes
exact zeros. The set in this assertion works simultaneously for every
finite-index subgroup containing $h$ projectively, with its own cusp step.
For every such $\theta$, every $\lambda>0$ and every infinite
$\tau$, we have $b_\tau=m$. At $\theta_0$, $b_\tau=\infty$ at
every positive scale. The same curve and distinguished parameter
work in those covers.
\end{theorem}

\begin{proof}
Choose a projective coordinate in which the complementary interval
is $(0,\infty)$ and take the primitive generator represented by
$h=\diag(L,L^{-1})$, $L>1$. The marked cusp is still denoted by
$[p]$ in these coordinates. We compute $c(V)$ in the original cusp
coordinates. A change of sign of a lift leaves all lengths and
absolute coefficients unchanged. To separate words with fewer
than $m$ occurrences we use the interval $O=(1/L,L)$. It is
disjoint from $\gamma O$
for every nonidentity projective $\gamma\in\mathcal L$. Indeed the images of the
gap are either disjoint from it or equal to it, and its stabilizer multiplies
slopes by $L^{2j}$. Put $X=\PP\setminus O$,
$H=L+L^{-1}$, $S=L-L^{-1}$, and $\sigma=\sqrt\rho+1/\sqrt\rho>2$.
For $\theta$ near $\theta_0=\pi/m$ define
\[
 k=\frac{\sigma+H\cos\theta}{S\sin\theta},\qquad
 b=(1+k^2)^{-1/2},\quad a=kb,\quad z=a+ib,\qquad
 J_z=\frac1b\begin{pmatrix}a&-1\\1&-a\end{pmatrix}.
\]
Since $a^2+b^2=1$, we have $J_z^2=-I$. Set
\[
 E_\theta=\cos\theta I-\sin\theta J_z,\qquad
 C_\theta=-\sqrt\rho\, E_\theta h.
\]
Conjugate the matrices back to the original coordinates for the switching system.
Since $\operatorname{tr}(E_\theta h)=H\cos\theta-Sk\sin\theta=-\sigma$,
$C_\theta$ has determinant $\rho$ and trace $1+\rho$. Hence it has the prescribed
positive eigenvalues. The parameter gives an immersed locally injective curve
since $\operatorname{tr}(E_\theta)=2\cos\theta$ has nonzero derivative.
In the projective group $C_\theta=E_\theta h$. Conversely, the
product $C_\theta h^{-1}$ represents $E_\theta$ and contains the
additional letter just once. This holds in each of the indicated
subgroups since it contains $h$.

In the circular coordinate $\arg(x-z)$ modulo $\pi$, $E_\theta$ acts by a
rotation of angle $\theta$ up to sign. For example, the real-linear functional
$(u,v)\mapsto u-zv$ multiplies by $(a-z)/b=-i$ under $J_z$, hence by
$e^{i\theta}$ under $E_\theta$. If $u\in(0,\pi)$ is the angular length of
the closed arc $X$, its complement has cotangent
$\big((1/L-a)(L-a)+b^2\big)/(bS)$, by the dot and cross products of the two
endpoint vectors. Thus $\cot u=(Ha-2)/(bS)$.
At $\theta_0$ the inequality $u<\theta_0$ is equivalent to
$Hk-S\cot\theta_0>2\sqrt{1+k^2}$. After multiplication by $S\sin\theta_0$
the left side is $H\sigma+4\cos\theta_0>0$. The difference of the squared sides
is $S^2(\sigma^2-4)>0$, using $H^2-S^2=4$. It follows that the $m$ compact
arcs $X_i=E_\theta^i X$, $0\le i<m$, are disjoint and leave an open
complement at $\theta_0$ and throughout a sufficiently small interval $I_m$
about it. This is a finite strict inequality at the prescribed spectrum.
Let $\mathcal L_i=E_\theta^i\mathcal L E_\theta^{-i}$ projectively. A nonidentity
element of $\mathcal L_i$ sends the complement of $X_i$ into $X_i$ by the
disjointness of translates of $O$. A reduced product of elements from
successively different factors sends a test point outside $\bigcup X_i$ into
the arc belonging to its first factor. Its displacement of that point is
bounded below. Thus $K_r=\langle\mathcal L_0,\ldots,\mathcal L_r\rangle$ is the
discrete free product of the indicated projective groups for $0\le r<m$.
This is the disjoint-domain case of the combination construction
\citep{maskit}. The positive separation just proved gives discreteness directly.

In a normalized word with $r<m$ occurrences, moving $E_\theta$
past a neutral factor $g$ replaces the latter by its conjugate.
More precisely, in projective coordinates,
\[
 g_0 E_\theta g_1\cdots E_\theta g_r
   =\left(\prod_{j=0}^r E_\theta^j g_j E_\theta^{-j}\right)E_\theta^r
   \in K_r E_\theta^r .
\]
Consequently, in cusp coordinates both $T$ and $WTW^{-1}$ belong
projectively to $K_r$, even though $W$ need not. By the discrete
cusp inequality \citep{shimizu}, if a discrete group contains $T$,
each determinant-one lift $V$ in it has $c_V=0$ or $w|c_V|\ge1$.
Indeed iterate $V_{n+1}=V_n T V_n^{-1}$. If $0<w|c_{V_0}|<1$, then
$w|c_{V_{n+1}}|=(w|c_{V_n}|)^2$ decreases strictly to zero. The recursion
$a_{n+1}=1-w a_n c_n$ gives bounded $a_n$ and then $a_n\to1$.
The remaining entries are $b_{n+1}=w a_n^2$, $d_{n+1}=1+w a_n c_n$,
so these distinct projective elements accumulate at $T$, a contradiction.

For $1\le r<m$ the nonidentity parabolics $T$ and $WTW^{-1}$
cannot commute. Indeed, $T$ is in factor zero and $WTW^{-1}$ is in
a conjugate of factor $r$. The centralizer of $T$ is contained in
factor zero. To see this, remove a final syllable in factor zero
from a conjugator, absorbing it in the conjugated element. A
nonempty remaining conjugator gives a reduced word of length at
least three. The same argument with factor $r$ shows that no
conjugate of a nonidentity element of that factor lies in factor
zero. If $c_W=0$, both parabolics
would fix the marked cusp, hence commute. Therefore $c_W\ne0$.
Applying the discrete cusp inequality to $WTW^{-1}$, whose lower left
entry in a compatible lift is $-w c_W^2$, gives $w|c_W|\ge1$.
This proves the uniform assertion for every shorter word on $I_m$.
The same argument can use the conjugates of a cover with its parabolic power.

At $\theta_0$ one has $E_{\theta_0}^m=-I$. The projective transformation
$E_{\theta_0}$ normalizes $K_{m-1}$ by permuting its factors cyclically.
The larger group $\langle\mathcal L,E_{\theta_0}\rangle$ is a union of at most
$m$ cosets of this closed discrete subgroup and is itself discrete.
As in Section~\ref{costsec}, the lengths of the images of $p$ by
the normalized products are bounded away from zero. If
$\lambda\sqrt\rho\ge1$, the same is true after rescaling. If
$\lambda\sqrt\rho<1$, then $(\lambda C_{\theta_0} h^{-1})^m$
is a scalar matrix whose powers converge to zero. Multiplying
these powers on the left by a neutral product moving $[p]$ gives
nonzero coefficients tending to zero. Theorem~\ref{budget} gives
$\lambda_c(C_{\theta_0})=1/\sqrt\rho$. For any fixed number of
occurrences the scale factor is constant. The positive lower bound
for the normalized products therefore gives $b_\tau=\infty$ in
the group and in each of the stated subgroups.

It remains to obtain the first strict return precisely at $m$. The map
$\Psi(\theta)=E_\theta^m[p]$ equals $[p]$ at $\theta_0$ and is a local
diffeomorphism there. Indeed
$E_\theta^m=\cos(m\theta)I-\sin(m\theta)J_{z(\theta)}$. Differentiation
at $\theta_0$ gives a nonzero multiple of $J_{z(\theta_0)}$, which has
no real eigenline. Shrink $I_m$ accordingly. Select every $\theta\in I_m$
for which $y=\Psi(\theta)$ is a conical point of $\Lambda$. Such a point
is different from every parabolic fixed point \citep[Sections~1--2]{beardon}.
For the base or a finite cover $L'$ as in the statement, there exist
$g_j\in L'$ such that $\|g_j^{-1}E_\theta^m p\|\to0$, where the matrices
are now in the original coordinates. In fact the ray from $i$ to $y$ can
be written $k_y a_t i$, with a rotation $k_y[p]=y$ and
$a_t=\operatorname{diag}(e^{t/2},e^{-t/2})$. Conicality gives elements
$g_j=k_y a_{t_j}b_j$ with $t_j\to\infty$ and $b_j$ in a compact subset
of $\SL_2(\R)$ up to sign, since $b_j i$ stays at bounded distance from $i$ and the stabilizer of $i$
is compact. For a finite cover use finitely many right-hand coset
representatives to replace the base elements, changing the distance by a
bounded amount. Now $E_\theta^m p$ is a nonzero multiple of $k_y p$.
It follows that $c_{g_j^{-1}E_\theta^m}\to0$. None is zero, for that would
make $y$ a cusp of the base. The products with $m$ positive occurrences
of the extra letter, including $h^{-1}$ between them, realize these matrices up to sign.
The lower bound at all smaller costs and Theorem~\ref{budget}
give $b_\tau=m$, since the scalar factor at each fixed cost is
positive and constant.

In a geometrically finite group the complement of the conical points in
$\Lambda$ is a countable set of parabolic points \citep{beardon}. Every relatively
open piece of $\Lambda$ has dimension $\delta$ since its countably
many translates cover $\Lambda$ by minimality and the maps are bi-Lipschitz.
Here $\delta>0$ (for example two hyperbolic maps with disjoint fixed point
pairs have powers giving a separated two-branch Cantor subset). Removing the
parabolics preserves this dimension. The local diffeomorphism now gives
dimension $\delta$ for the selected set arbitrarily close to $\theta_0$,
also on the matrix curve by local regularity. For instance one
can take $y$ to be an attracting fixed point of a hyperbolic
element of the neutral group. Its inverse powers contract the
corresponding column, and some positive power belongs to each
given finite-index subgroup. Translates of $y$ by powers of $T$
approach the marked cusp.
\end{proof}

\clearpage
\appendix
\section{The ordinary means when contraction is allowed}\label{app}
All observations in this appendix are in ordinary time. In order
to compare the four assertions for different families, denote by
$F$ the existence of a fiber-chaotic law and by $E$ and $T$ the
existence of a law making the whole plane mean scrambled in the
Euclidean and truncated metrics, respectively. Write $\mathsf{Ext}$
if a residual set of laws satisfies \eqref{four}. These existence
statements allow different laws.

\begin{theorem}\label{main}
For every nonempty finite family in $\GL_2(\R)$,
\[
                 \mathsf{Ext}\iff T\ \Longrightarrow\ E\ \Longrightarrow\ F .
\]
Both one-way implications are strict, even for positive determinants
less than one. The possible values of $(F,E,T,\mathsf{Ext})$ are precisely
$0000,1000,1100,1111$.
\end{theorem}

\subsection{The upper means}
We use $\T$ and $\Fr_n(u,k)$ as in Section~\ref{chaos}.
A finite test at level $k\ge2$ requires a single finite word for which
each $u\in\T$ has some $n\ge k$ in the word satisfying the indicated
strict inequality. The lower tests are $\norm{P_nu}<1/k$,
$M_n(u)<1/k$ or $T_n(u)<1/k$. The upper tests are
\begin{equation}\label{testsupper}
 \norm{P_nu}>k,\qquad M_n(u)>k,\qquad \Fr_n(u,k)>1-1/k,
\end{equation}
respectively. We take $k$ integral.

\begin{lemma}\label{category}
If the required tests can be met in every cylinder at every level,
their simultaneous satisfaction for all levels is residual. For the
instantaneous tests this gives $F$, for the mean tests it gives the
respective extreme limits. In each case the tests separately concern
all directions. The words for different tests may differ.
\end{lemma}
\begin{proof}
A fixed strict inequality persists on an open neighborhood of a
direction. For a frequency inequality keep the same successful
indices. Compactness gives finitely many times whenever a law works
on the entire circle at a given level. All extensions of the resulting
prefix work as well. The sets in question are open and dense and
$\Om$ is a compact metrizable Baire space. For $r>0$ use
\[
 M_n(ru)=rM_n(u),\quad T_n(ru)\le\max(1,r)T_n(u),\quad
 T_n(ru)\ge\Fr_n(u,k)\quad(rk\ge1).
\]
Moreover $M_n(ru)\ge rk\Fr_n(u,k)$. Conversely, extreme truncated
upper limits for all vectors give the frequency test by applying
$T_n$ to $u/(2k)$, since
$T_n(u/(2k))\le(1+\Fr_n(u,k))/2$.
\end{proof}

An existing common law for a lower condition can be appended to
any prefix $P$ of length $p$, by applying the law to $Pu$.
The initial sum divided by the new length tends to zero.
For any upper test a word working at a sufficiently large level $l$
from the empty prefix also suffices after $P$. Apply it to
$Pu/\norm{Pu}$ and choose $l$ so that
\[
 l\ge k,\quad m(P)l\,\frac{l}{p+l}> k,\qquad
 \frac{l-1}{p+l}>1-1/k.
\]
Indeed $m(P)$ bounds the relative length from below, and at least
the fraction $l/(p+l)$ of the observations comes from the new word.
In particular, if a fiber-chaotic law exists, such laws form a residual set.
When \eqref{contract} holds, repetition of the contracting word gives all
lower tests, since its finitely many intermediate prefixes have
bounded norms.

\begin{lemma}\label{spectral}
Under any of $F,E,T$, every nonzero $\Gamma$-orbit is unbounded
and some word has product $W$ of spectral radius greater than one.
There is a line $L$ such that repetitions of this word send compact
subsets of $\R^2\setminus L$ uniformly to infinity at all letter times.
\end{lemma}
\begin{proof}
For $E$ or $T$ the lower condition implies $\liminf_n\norm{P_ny}=0$.
If $\Gamma y$ is bounded, choose from it a basis of its span.
Every product is bounded by the same constant on that basis, hence
in operator norm on the span. Applying the bound to all suffixes
after a small value yields $P_ny\to0$, contradicting positive upper
mean. For $F$ unboundedness is part of the hypothesis.

Choose $B_i\in\Gamma$ with $\norm{B_i}\to\infty$ and
$B_i/\norm{B_i}\to S$ along a subsequence. If $S$ is invertible,
$m(B_i)>1$ eventually. Otherwise write $S=y\otimes f$, so
$Sz=f(z)y$. If $f(Cy)\ne0$ for some $C\in\Gamma$, then
$\tr(CB_i)/\norm{B_i}\to f(Cy)$ and eventually $|\tr(CB_i)|>2$.
Otherwise $\R y=\ker f$ (take $C=I$) is invariant. Since $\Gamma y$
is unbounded, some product has an eigenvalue of modulus greater
than one on this line.
If both eigenvalues of $W$ have modulus greater than one, then
$\norm{W^{-j}}\to0$ and any $L$ works. Otherwise take the eigenline
of smaller modulus. The coefficient along the other eigenline is
bounded away from zero on the compact set. The finitely many proper
prefixes have positive minimum singular values.
\end{proof}

\begin{theorem}\label{amplify}
For $D=M$ or $T$, put $b_M=\infty$ and $b_T=1$. There exists
a law with $\liminf_N D_N(v)=0<\limsup_N D_N(v)$ for every
$v\ne0$ if and only if for a residual set of laws we have
$\liminf_N D_N(v)=0$ and $\limsup_N D_N(v)=b_D$ for every $v\ne0$.
\end{theorem}
\begin{proof}
Fix the given law and $W,L$ from Lemma~\ref{spectral}. Suppose the
corresponding upper test fails at some level $k$ from the empty
prefix. For each $m$ take $v_m\in\T$ with $P_mv_m\in L$.
For $0\le s<t\le m$, $t-s\ge k$, the segment from $s+1$ to $t$
must fail the test at time $t-s$ on $P_sv_m/\norm{P_sv_m}$.
Indeed, success would hold near both signs of this vector. Continue
the segment through time $m$. The image of the compact complement
of the two neighborhoods under $P_mP_s^{-1}$ misses $L$. Repeating
$W$ now gives the required upper inequality on the complement and
preserves the earlier time. The two witnessing times need not
agree. In particular, the contradiction uses a test on a new
finite word starting at time $s$, with its own time origin.

Take $v_m\to v$ along a subsequence and put $a_j=\norm{P_jv}$.
For every fixed interval, failure passes to this same limit by
openness of success. Indeed the map
$u\mapsto P_su/\norm{P_su}$ is continuous and the chosen subsequence
eventually has $m\ge t$ for each fixed $t$. Thus no new choice of
$v$ is made when the interval changes. With
$C=\max\{1,k,(\max_{A\in\A}\norm A)^k\}$ and $\theta=1-1/k$ we have
for every $0\le s<t$, respectively,
\begin{align}
 \sum_{s<j\le t}a_j&\le C(t-s)a_s, \label{eucl}\\
 \#\{s<j\le t:a_j>Ca_s\}&\le\theta(t-s). \label{trun}
\end{align}
For intervals shorter than $k$ use the bound on the letters. In
\eqref{eucl} let $t\to\infty$ with $s$ fixed. The upper mean is at
most $Ca_s$, and $\liminf_s a_s=0$, a contradiction.

For the truncated mean we count large terms instead of adding
their lengths. Fix $0<\delta<1$ and an integer $q\ge1$. Choose $s$
so that $a_s\le\delta C^{-q}$. In $I=\{s,\ldots,t\}$ put
$E_r=\{j\in I:a_j\le\delta C^{r-q}\}$ for $0\le r\le q$.
Then $s\in E_0\subset\cdots\subset E_q$. Each maximal interval
$\{i+1,\ldots,h\}$ of $I\setminus E_r$ has left neighbor $i\in E_r$.
A point $j$ outside $E_{r+1}$ in this gap has
$a_j>\delta C^{r+1-q}\ge Ca_i$. By
\eqref{trun} such points occupy at most a fraction $\theta$ of
the gap. Summing and iterating gives
$\#(I\setminus E_q)\le\theta^q\# I$. Thus
$\limsup_t T_t(v)\le\delta+\theta^q$. Letting $q\to\infty$ and
$\delta\downarrow0$ gives the other contradiction.
All upper tests therefore hold. The prefix estimates and
Lemma~\ref{category} give the residual assertion. The converse
follows from nonemptiness.
\end{proof}

Intersecting the two residual sets gives
$\mathsf{Ext}\iff(E\ \text{and}\ T)$ even when the two original
laws differ. Also $E$ and $T$ each imply $F$. For $T$, use one
law provided by Theorem~\ref{amplify}. If $\norm{P_n v}\le R$
for all $n$, then $T_N(v/(2R))\le 1/2$ for every $N$, contrary
to the upper limit one. Thus every nonzero vector has unbounded
orbit under this law. If \eqref{contract} holds, $T$ already implies
$\mathsf{Ext}$, by the Euclidean lower test and the upper frequency test.
If \eqref{contract} fails, apply Theorem~\ref{chaosthm}. This proves
the implications without any determinant restriction.

\subsection{A contracting product and a test on one line}\label{sect:rev}
Assume \eqref{contract} holds. If there is no product of spectral radius
greater than one, Lemma~\ref{spectral} excludes all three properties.
Otherwise fix $W,L$ as in that lemma and a unit vector $e$ on $L$.
For a word of length $m$ with chronological letters $A_1,\ldots,A_m$
form
\[
 v_0=e,\qquad v_{i+1}=A_{m-i}^{-1}v_i,\qquad
 a_i=\norm{v_i}\quad(0\le i\le m).
\]
Inverses occur only in the evaluation of a word. The products
used for switching are still forward products.

\begin{proposition}\label{line}
Under these hypotheses $F,E,T$, respectively, hold if and only
if for every integer $k\ge2$ some word and $k\le n\le m$ satisfy
the respective condition
\begin{align}
 a_{m-n}/a_m &> k, \label{fline}\\
 \frac1n\sum_{i=m-n}^{m-1}a_i/a_m &> k, \label{eline}\\
 \frac1n\#\{m-n\le i<m:a_i/a_m>k\}&>1-1/k. \label{tline}
\end{align}
\end{proposition}
\begin{proof}
The unit vector $u=v_m/a_m$ spans $P_m^{-1}L$ and
$\norm{P_ju}=a_{m-j}/a_m$. Necessity follows from the corresponding
whole-circle upper test, using Theorem~\ref{amplify} for the two
means. For $F$, compactness yields a finite list of upper
observations, and we take $m$ to be the last one in the list.
Conversely, the indicated estimate holds on neighborhoods
of both signs of $u$. Continue through the word and repeat $W$
to deal with the compact complement as in the proof of
Theorem~\ref{amplify}. This gives every upper test of the specified
type. The contracting product supplies every lower test.
\end{proof}

\subsection{A distribution criterion}
With the notation and assumptions of Proposition~\ref{line}, put
\[
 D(x)=\sup_{\substack{m\ge1,\ w\in\A^m\\0\le s<t\le m}}
       \frac{\#\{s\le i<t:a_i>x a_t\}}{t-s}\qquad(x>1).
\]
One may end the evaluation at $t$. No prescribed initial string
of inverse letters is required.

\begin{theorem}\label{tail}
For $x,y>1$ we have $D(xy)\le D(x)D(y)$. Moreover
\begin{align*}
 F&\ \Longleftrightarrow\ D(x)>0\quad\text{for every }x>1,\\
 E&\ \Longleftrightarrow\ x D(x)\ge1\quad\text{for every }x>1,\\
 T&\ \Longleftrightarrow\ D(x)=1\quad\text{for every }x>1.
\end{align*}
In particular, if $T$ fails then $D(x)\le Cx^{-\delta}$ for
some $\delta>0$.
\end{theorem}
\begin{proof}
Write $d(x)$ for the fraction on a given interval. Decompose the
indices with $a_i>x a_t$ into maximal runs $[b,j)$.
Then $a_j\le x a_t$ even if $j=t$. Within each run the indices
with $a_i>xy a_t$ have $a_i>y a_j$, whence
\[
                    d(xy)\le d(x)D(y).
\]
Taking suprema proves submultiplicativity. Iteration at a point
where $D(x)<1$ and monotonicity give the decay assertion
(including the case $D(x)=0$). The tests for $F$ and $T$ follow
from Proposition~\ref{line}. Indeed, a single high ratio allows
us to start an interval at that index. A ratio beyond
$(1+\max_{A\in\A}\norm A)^k$ requires more than $k$ steps,
so the length restriction is automatic at sufficiently high levels.

If $xD(x)<1$ at one point, integrate the distribution of ratios
on $[0,1]$ and the intervals $[x^j,x^{j+1}]$, $j\ge0$. Each mean
is at most $1+(x-1)\sum_{j\ge0}(xD(x))^j$. Conversely, failure
of $E$ bounds every interval mean by some $M\ge1$, again because
bounded lengths give bounded ratios. Hence $D(y)\le M/y$.
For $1<u<x$ the run estimate gives
$d(x)\le d(u)Mu/x$. Integration over $u$ gives
$M\ge d(x)x\log(x)/M$. Thus $xD(x)\le M^2/\log x$, which is
strictly less than one for large $x$.
\end{proof}

\subsection{A family with a threshold for the Euclidean mean}
The distinction between \eqref{eline} and \eqref{tline} concerns
the distribution of large ratios within a single interval. In
the following family the correctly chosen digits yield unbounded
averages for part of the parameter range. For the truncated mean
we shall need a uniform estimate also for words which depart from
these digits and subsequently return.
Define the matrices by specifying their inverses. Let
$q=10^6$, $\beta=50$, $\Lambda=q/2$ and define
\[
 d_0=10,\quad
 d_i=\begin{cases}1 & i=2^j,\quad j=0,1,2,\ldots,\\
                   0 &\text{otherwise}\end{cases}\quad(i\ge1),
 \qquad
 \xi_i=\sum_{j=0}^{\infty} d_{i+j}q^{-j},\quad \alpha=\xi_0 .
\]
For $e_z=(z,1)^{\mathsf t}$ define $R$ by
$Re_\alpha=\Lambda e_\alpha$, $Re_\beta=\frac12 e_\beta$.
For $1/4\le h<1$ put
\[
 D_d=h_d\begin{pmatrix}q&-qd\\0&1\end{pmatrix},\qquad
 h_0=h_{10}=1,\quad h_1=h,\qquad
 \A_h=\{R^{-1},D_0^{-1},D_1^{-1},D_{10}^{-1}\}.
\]
Thus the action of a digit in the reverse evaluation is
$D_de_z=h_d e_{q(z-d)}$. Selecting the prescribed digits from
$\alpha$ gives successive slopes $\xi_i$.

\begin{theorem}\label{sparse}
All four letters of $\A_h$ have determinant in $(0,1)$ and
\eqref{contract} holds. For every $1/4\le h<1$ the family satisfies $F$
and fails $T$. It satisfies $E$ exactly when $h\le1/2$.
\end{theorem}

\begin{proof}
The determinants of $R,D_d$ are $q/4,qh_d^2$.
The product $RD_0$ has determinant $q^2/4$ and trace
\[
 \frac{q(-\Lambda\alpha+\beta/2)+\Lambda\beta-\alpha/2}
      {\beta-\alpha}.
\]
Since $10<\alpha<10.001$, the absolute trace is less than $q^2/5$.
A nonreal pair of eigenvalues has common modulus $q/2$. In the
real case they have the same sign, and if one had modulus at most
one the absolute trace would be at least $q^2/4$. Thus a power
of $D_0^{-1}R^{-1}$ contracts. Apply Proposition~\ref{line} to
$W=R^{-1}$ and $L=\R e_\alpha$. The ratios are unchanged if we
start at $e_\alpha$ without normalizing it.

Put $p=\log_2(1/h)>0$. Along the prescribed infinite string of
digits,
\[
 a_i=\norm{e_{\xi_i}} h^{\#\{j\ge0:2^j<i\}}
       \asymp (i+1)^{-p}.
\]
Taking $m=n\to\infty$ gives \eqref{fline}, and also \eqref{eline}
when $p\ge1$, since
$n^{p-1}\sum_{j=1}^n j^{-p}$ is then unbounded. It remains to
bound the other tests for \emph{all} reverse strings.

Call $|z|\ge1000$ the outside region. On that region any digit
keeps the slope outside and increases length by a factor greater
than $100$. A run of $R$'s at the very beginning fixes $\alpha$
and multiplies length by $\Lambda$ per step. From $\alpha$ a
correct digit follows the displayed expansion, while a wrong digit
sends the slope outside and increases length by a factor greater
than $100$. The same holds at every $\xi_i$, since
$0\le\xi_i-d_i<0.001$.

After at least one digit, a run of $b\ge1$ copies of $R$ will
start at a slope $z$ in
\[
                  [-50,2]\ \cup\ \{|z|\ge1000\}.
\]
To verify this inductively, resolve $e_z$ in the two eigenvectors.
The new slope is
\[
 \alpha+q^{-b}\Delta,\qquad
 \Delta=\frac{(\beta-\alpha)(z-\alpha)}
                {\beta-z+q^{-b}(z-\alpha)} .
\]
In both starting regions $-45<\Delta<-6$. Indeed the ratio
$(z-\alpha)/(\beta-z)$ is between $-0.61$ and $-1/6$ on the
first region, and between $-1.05$ and $-0.95$ on the second.
The denominator correction is a factor within $2/q$ of one.
Each step in this run multiplies length by at least $\Lambda/100$.
For the first step use the functional $(x,y)\mapsto\beta y-x$,
multiplied by $\Lambda$ under $R$, and
\[
 \frac{|\beta-z|}{\sqrt{1+\beta^2}\sqrt{1+z^2}}>1/100
\]
on the starting regions. The same bound holds for the intermediate
slopes within $45/q$ of $\alpha$.
After $i\le b$ matching digits the slope is
$\xi_i+q^{i-b}\Delta$. For $i<b$ it is within $0.002$ of $d_i$.
A wrong choice takes it outside and multiplies length by more than
$100$, directly from $D_de_z=h_de_{q(z-d)}$.
For $1\le i<b$ it belongs to $[-50,2]$. At $i=b$ it belongs to
$[-45,-4]$, so any further digit takes it outside and again
expands by more than $100$. This proves the assertion about the
start of the next run and exhausts the possibilities. In particular
the pole of the projective formula is never reached.

Count positions from zero at the start of each matching string.
All its slopes, including the last one, have modulus at most $50$.
If $0\le i<j$ are positions in this string, the length ratio is
at most
\begin{equation}\label{power}
  51h^{-\#\{l:i\le2^l<j,\ l\ge0\}}
       \le C_h\left(\frac{j+1}{i+1}\right)^p .
\end{equation}
Indeed the number of powers of two less than $j$ differs from
$\log_2(j+1)$ by at most one. For any subinterval of $l$ steps,
at least half of its $l$ input positions, those nearest the end,
therefore have lengths at most a constant times the final length.
For $p<1$ the sum of all $l$ input lengths is at most $C'_h l$
times the final length. For the latter assertion sum
$((l+1)/(r+1))^p$ over $0\le r<l$, which bounds the sum of the
ratios in \eqref{power} up to $C_h$ even for a later starting
position.

We can therefore decompose any reverse word into its initial run
of $R$'s, its initial matching string, individual outside or
incorrect digit steps, and blocks consisting of $b$ copies of $R$
followed by at most $b$ matching digits. Omit empty pieces. If
there are $l$ matching digits in such a block,
the ratio of the final length to the initial length is at least
\[
              (\Lambda/100)^b 4^{-l}/51>1 .
\]
The same lower bound with the corresponding lengths applies to
every nonempty initial part ending among the matching digits.
Prefixes consisting of $R$'s alone expand as well. Thus after
the initial matching string the endpoints of the successive blocks
and outside steps have nondecreasing lengths, even if the last
block is stopped early.

Consider any interval of steps $[s,t)$, with input lengths
$a_s,\ldots,a_{t-1}$ and output length $a_t$. Cut it according to
this partition. Each piece ends with length at most $a_t$, except
possibly the initial $R$ run if followed by the initial matching
string. Treat that run and string as one block in the estimates
below. For a piece consisting of $b'$ successive $R$ steps and
then $l'$ matching steps, either number may be zero and there is
no need to assume $l'\le b'$. The matching part has the estimates
just proved relative to the end of the piece. The length at its
start is at most $C_h(l'+1)^p$ times the end length. The input
lengths of the preceding $R$ steps are bounded, relative to the
same endpoint, by
\[
            C_h(l'+1)^p(\Lambda/100)^{-j},\qquad 1\le j\le b'.
\]
If $l'\ge b'$, at least a quarter of the whole piece is controlled
by the last half of the matching part. If $l'<b'$, use the first
half of the $R$ steps, rounded up. The exponential factor there
dominates $(b'+1)^p$ uniformly. For $p<1$ the geometric sum is
at most a constant times $b'+l'$ for a nonempty piece. The
same conclusions for a lone matching part or an expanding digit
are immediate. Consequently for a constant $C$ independent of
the word and interval,
\begin{align*}
 \#\{s\le i<t:a_i\le C a_t\}&\ge(t-s)/4,\\
 \sum_{i=s}^{t-1}a_i&\le C(t-s)a_t\qquad (p<1).
\end{align*}
Use $s=m-n$ and $t=m$ in Proposition~\ref{line}. For $k>\max(4,C)$ the first estimate makes the strict frequency
test impossible on every such interval. For $p<1$ the second
estimate rules out the Euclidean test as well. At $p=1$ only
the frequency obstruction remains, as the harmonic sum shows.
\end{proof}

The family $\{I/2\}$ realizes $0000$ and $\{I/2,2I\}$ realizes
$1111$. Theorem~\ref{sparse} realizes $1000$ and $1100$. This finishes
Theorem~\ref{main}. There is also a consequence for individual laws.

\begin{corollary}\label{asymptotic}
Whenever $E$ holds but $T$ fails, every law witnessing $E$ has a
line on which $T_N(v)\to0$. For a residual set of laws this occurs
while $\liminf M_N(v)=0$ and $\limsup M_N(v)=\infty$ on every
nonzero vector.
\end{corollary}
\begin{proof}
For any such law $T_N\le M_N$ gives zero lower truncated means on
the whole plane. Failure of $T$ forces zero upper truncated mean
on some nonzero vector. The scaling estimate in
Lemma~\ref{category} extends this to its line. Apply
Theorem~\ref{amplify} for the last assertion.
\end{proof}

\subsection{Separation without contraction}
When no product contracts uniformly, the obstruction to mean
chaos can already occur for a pair of rational matrices. We apply
Theorem~\ref{chaosthm} to the following example.

\begin{theorem}\label{pair}
Let
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 B=\begin{pmatrix}0&7/4\\1&-1/2\end{pmatrix}.
\]
Then $\{U,B\}$ satisfies $F$ but none of $E,T,\mathsf{Ext}$. The family
$\{U,B,I\}$ satisfies $\mathsf{Ext}$.
\end{theorem}
\begin{proof}
The eigenvalues $(-1\pm\sqrt{29})/4$ of $B$ both have modulus
greater than one. Long runs of $B$ therefore give the third
inequality of \eqref{tests} after any prefix. For the small values
we use the product
\[
 D=B^2U^4B=\diag(a,b),\qquad a=49/8,\quad b=-7/8 .
\]
On the slope $s=x/y$, $U$ adds one and $D$ multiplies by $-7$.
For each positive integer $L$, direct multiplication gives
\[
          U^{7L}DU^L=D,\qquad U^{49L}DU^{14L}DU^L=D^2 .
\]
Consider the second word acting from right to left on $(X,Y)$
with $Y\ne0$ and $|X/Y|\le L$. At the beginning of the middle
run the slope is $-7(X/Y+L)\in[-14L,0]$. Choosing an integer
$0\le j\le14L$ nearest to $7(X/Y+L)$ gives a slope of modulus
at most $1/2$ and hence a length at most $\sqrt5\,|bY|/2$.
The time $j$ can vary with the slope, but the product at the end
of the word is always $D^2$.

Fix a prefix with product $P$ and let $c=m(P)/\sqrt2$. For
$(x,y)^{\mathsf t}=Pu$, $u\in\T$, the two closed sets given by
$|y|\ge c$ and $|x|\ge c$ cover the circle. Choose $m\ge k$
so large that
\[
       \sqrt5\,|b|^{m+1}\norm P/2<1/k,\qquad
       a^{m+2}c-|b|^{m+2}\norm P/2>0 .
\]
Apply $D^m$. On the first set the resulting slopes are bounded.
Take $L$ larger than their absolute values and append the word
with product $D^2$ used above. This gives a small observation
for each direction of the first set. The current product is
$D^{m+2}P$. Apply $B$. On the second set the second coordinate
is now $a^{m+2}x-b^{m+2}y/2$, which is bounded away from zero.
Repeating the construction on this set with new $m,L$ preserves
all the earlier times. The finite word argument gives $F$.

Since $|\det B|=7/4$, a bounded sequence of partial products
could use only finitely many $B$'s. The remaining $U$-tail has
unbounded norms. Hence \eqref{compact} fails, and the absolute
determinants exclude \eqref{contract}. Apply
Theorem~\ref{chaosthm} and Proposition~\ref{wait}.
\end{proof}

The two families generate the same set of products when the
empty word is included. In the second family a vector can remain
at the length attained during the middle run for as many steps
as desired. For the first family, Lemma~\ref{esc} rules out a
common mean scrambled plane under every switching law.

\pdfbookmark[1]{Use of generative AI}{disclosure}
\section*{Use of generative AI}
ChatGPT (OpenAI) was used to formulate candidate results, develop and
revise proofs, draft the text and check references.

\pdfbookmark[1]{References}{paperreferences}

\end{document}